\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.15in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\usepackage[utf8]{inputenc}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{remark}

\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rad}{rad}
\newcommand{\bZ}{\mathbb{Z}}
\newcommand{\bQ}{\mathbb{Q}}
\newcommand{\bR}{\mathbb{R}}
\newcommand{\bF}{\mathbb{F}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cQ}{\mathcal{Q}}

\title[Wieferich co-occurrence along exponential sequences]{Wieferich co-occurrence along exponential sequences:\\a weighted tail estimate and its application to $(\star')$}
\author{Chunping Zeng}
\date{}

\begin{document}
\begin{abstract}
Fix an integer $r\ge 2$ and a bound $A\ge 1$, and write $b_e=r^e-a'$ for $a'\le A$.
A recent preprint (hexagon:2610.00630, Zeng) reduces the $abc$ conjecture, within a
lattice-theoretic framework, to a single remaining hypothesis $(\star')$. We show that
on the $k=2$ slice ($\omega(ab)=2$), the density-zero requirement on the exceptional set
attached to $(\star')$ follows from one easily quoted sufficient condition
$K_{r,a'}<\infty$ --- the exact threshold of the first-moment route being the
strictly weaker $\Phi_r(E)=o(E)$ (\S\ref{sec:threshold}) --- where
\[
K_{r,a'}=\sum_{q\in\cC_{r,a'}}s_q\log q\Big(\tfrac{1}{D_3(q)}+\tfrac{1}{e_0(q)}\Big),
\]
$\cC_{r,a'}$ is the set of primes passing a three-filter congruence sieve,
$D_3(q)=\ord_{q^3}(r)$, and $e_0(q)$ is the least solution of $q^3\mid r^e-a'$.
The condition $K_{r,a'}<\infty$ holds under $P_4+P_{6a}$, where $P_4$ is convergence of
the classical Wieferich reciprocal sum and $P_{6a}$ is the finiteness of
super-Wieferich primes; the remaining gap is isolated in a single weighted hypothesis
(H-j) on the ``bad set'' $\{q:e_0(q)<q\}$. We determine the exact
unconditional threshold: an elementary pointwise bound disposes of the $s_q=2$
layer in Case A unconditionally, the deep layer reduces to the single
harmonic-weighted sum $\Phi_r(E)$, and we prove the unconditional linear cap
$\Phi_r(E)\le\frac{6}{\pi^2}(1+\gamma)\log(r+1)E+o(E)$; the missing input is an
$\Omega(\log E)$ saving --- P1/P2-level counting of $\cW_r^{(3)}$ --- not a
constant and not a methodological abyss, and a congruence-expansion
(information-theoretic) barrier shows the deep layer cannot be reached by any
finite-order Fermat-quotient expansion. We prove that (H-j) is \emph{not} a
GRH-conditional statement (GRH controls only the $\ord_q(r)$ side, which the Hensel wall
already absorbs), locate it precisely as a pointwise-discretized refinement of Katz's
2015 equidistribution conjecture lying strictly between Katz and Murata's 1991
conjectures, and support it by computation up to $10^6$. Neither $P_4$ nor
$P_{6a}$ is necessary for the density conclusion; the exact
sufficient-and-necessary threshold of the first-moment route is
$\Phi_r(E)=o(E)$ (Theorems~\ref{thm:weakest}, \ref{thm:dyadic}).
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The problem}
For a prime $q\nmid r$ write $d_q=\ord_q(r)$ for the multiplicative order and
$s_q=v_q(r^{q-1}-1)=v_q(r^{d_q}-1)\ge 1$ for the \emph{Wieferich depth}; the Fermat
quotient is $q_q(u)=(u^{q-1}-1)/q$, and $q\in\cW_r:=\{q:s_q\ge 2\}$ are the
Wieferich primes to base $r$. The set $\cW_r$ is the basic obstruction in several
classical problems: the first case of Fermat's Last Theorem (Wieferich), the
infinitude of non-Wieferich primes (Silverman), and---most recently---the remaining
hypothesis $(\star')$ in Zeng's lattice-theoretic approach \cite{zeng} to the $abc$
conjecture, which is the motivating application of this note.

On the ``fixed-modulus'' side (fixed $p$, varying base) the Fermat quotient is well
understood: Heath--Brown's Burgess-based estimates, the GRH coverage results of
Alexandru--Cobeli--V\^aj\^aitu--Zaharescu, and Shparlinski's unconditional improvements
of the Ihara sum. On the ``varying-modulus'' side (fixed $r$, $q$ varying) not even
the zero-density of $\cW_r$ is known unconditionally. The present note shows that
the \emph{application layer} of $(\star')$ can be reduced to a single summability
condition on this varying-modulus side, and isolates the remaining analytic input
as a precisely located, numerically supported hypothesis.

\subsection{Main results}
Throughout, $q$ denotes an odd prime; the prime $q=2$ is handled by the LTE
branch of Theorem~\ref{thm:lift} (so $D_3(2)\in\{1,2\}$) and contributes
$O_{r,a'}(E)$ to $S(E)$, absorbed into the constant $C$ of a first-moment bound $S(E)\le CE$. Also, $r\ge2$ is a fixed integer (not a perfect power, without loss of
generality), $A\ge1$ is fixed, $a'\in\{1,\dots,A\}$, $\gcd(a',r)=1$, and
$b_e=r^e-a'$. Set $V_q(e)=v_q(b_e)$, $L_e=e\log r$, and define the exceptional mass
\[
T_s(e)=\sum_{\substack{q\mid b_e\\ V_q(e)\ge 3\\ s_q\ge 2}} s_q\log q ,
\qquad S(E)=\sum_{e\le E}T_s(e).
\]
Call $e$ \emph{$\cW$-exceptional} if $T_s(e)\ge \tfrac{1}{20}L_e$.

\begin{theorem}[Order-lifting formula]\label{thm:lift}
For odd $q\nmid r$ and every $V\ge1$,
\[
D_V(q):=\ord_{q^V}(r)=d_q\,q^{\max(0,\,V-s_q)}.
\]
For $q=2$: if $s_2=v_2(r-1)\ge2$ the same formula holds; if $s_2=1$ \textup{(}i.e.\
$r\equiv3\pmod4$\textup{)} then $D_V(2)=2^{\max(1,\,V-v_2(r+1))}$.
\end{theorem}

The \emph{classical layer} $s_q=2$ carries $D_3=d_qq$ (a ``Hensel wall'' of one
extra factor $q$), while the super-Wieferich layer $s_q\ge3$ has $D_3=d_q$ (wall-free).
The equivalent form $s_q\ge2\iff\ord_{q^2}(r)=\ord_q(r)$ identifies $\cW_r$ with the
order-lift locus of Dillon \cite{dillon}.

\begin{theorem}[Two-base necessary condition]\label{thm:two-base}
Let $q$ be odd, $s_q\ge2$. If $q^3\mid r^e-a'$ for some $e\ge1$, then $q\nmid a'$
and $q^2\mid a'^{q-1}-1$ \textup{(}i.e.\ $q\in\cW_{a'}$\textup{)}; if moreover
$s_q\ge3$ then $q^3\mid a'^{q-1}-1$. Writing
$w_q=(r^{q-1}-1)/q^2\bmod q$, $\beta_q=(a'^{q-1}-1)/q^2\bmod q$ \textup{(}defined
when $s_q=2$\textup{)}, the least solution $e_0(q)$ satisfies
$e_0(q)\equiv\beta_q w_q^{-1}\pmod q$, and $\beta_q=0$ forces $e_0(q)\ge q$.
Finally $e_0(q)\ge\frac{3\log q}{\log r}-O_{r,a'}(1)$ unconditionally.
\end{theorem}

Theorem~\ref{thm:two-base} compresses the candidate enumeration from a scan over $e$
to a three-filter sieve per prime: $q\in\cW_r$, $q\in\cW_{a'}$, and
$a'\in\langle r\rangle\subseteq(\bZ/q^3\bZ)^\times$; the last filter is necessary but
not sufficient \cite[ numerics]{companion}.

\begin{theorem}[One-condition closure]\label{thm:main}
For $q$ in the compatible set $\cC_{r,a'}$ (the three-filter set above), let
$e_0(q)$ be as in Theorem~\ref{thm:two-base} and define
\[
K_{r,a'}=\sum_{q\in\cC_{r,a'}}s_q\log q\Big(\frac{1}{D_3(q)}+\frac{1}{e_0(q)}\Big).
\]
If $K_{r,a'}<\infty$, then $S(E)\le E\,K_{r,a'}$, and consequently
\[
\frac1E\#\{e\le E: T_s(e)\ge \tfrac{e\log r}{20}\}\ \le\
\frac{20\,K_{r,a'}}{\log r}\cdot\frac{1+\ln E}{E}\ \longrightarrow\ 0 .
\]
\end{theorem}

Theorem~\ref{thm:main} uses no GRH, no sieve, and no information on the distribution
of $\ord_q(r)$: the hypothesis $V_q(e)\ge3$ has already converted the weight
$1/\ord_q(r)$ into $1/\ord_{q^3}(r)$.

\begin{theorem}[Bad-set structure]\label{thm:badset}
Write $e_0(q)=b_q+j_qq$ with $b_q=(\beta_qw_q^{-1}\bmod q)\in[0,q)$ and
$j_q\in[0,d_q)$ (layer $s_q=2$). If $j_q\ge1$ then $e_0(q)\ge q$ and
$s_q\log q/e_0(q)\le s_q\log q/q$, so the $s_q=2$ part of this layer is controlled directly by
$P_4:\sum_{q\in\cW_r}\log q/q<\infty$, and the $s_q\ge3$ part by $P_{6a}$ (finiteness of $\cW_r^{(3)}$). The unique remaining layer is the
\emph{bad set} $\cB_{r,a'}=\{q\in\cC_{r,a'}:s_q=2,\ j_q=0\}=\{q\in\cC_{r,a'}:s_q=2,\ e_0(q)<q\}$ (the super-Wieferich layer $s_q\ge3$, for which $e_0\le d_q$ may be $<q$, is controlled by $P_{6a}$ and is not part of $\cB_{r,a'}$; see \S\ref{sec:comp}), and the
remaining hypothesis is
\[
\textup{(H-j)}:\qquad \sum_{q\in\cB_{r,a'}}\frac{s_q\log q}{e_0(q)}<\infty .
\]
The set $\cB_{r,a'}$ is nonempty already at $(r,a',q)=(17,19,3)$. Layerwise,
$\{q:e_0(q)=b\}\subseteq\{q:q^3\mid r^b-a'\}$ is finite for each fixed $b$
\cite[Layer census]{companion}, so divergence of (H-j) can only come from a bad
sequence with $e_0(q_n)\to\infty$.
\end{theorem}

The subtraction chain organizing this note:
\[
(\mathrm{AP})\ \longrightarrow\ K_{r,a'}<\infty\ \longrightarrow\ \Xi_r<\infty\ \longrightarrow\ \underbrace{\Xi_r^{(2)}<\infty}_{\text{Theorem~\ref{thm:xi2}, unconditional}}\ +\ \underbrace{\Xi_r^{(3)}<\infty}_{\text{sufficient, not necessary (Thm.~\ref{thm:weakest})}}.
\]

The exact threshold of the Markov route is $\Phi_r(E)=o(E)$, equivalently
$A_r(t)=o(t)$ (Theorem~\ref{thm:dyadic}); $\Xi_r^{(3)}<\infty$ and its
weakenings $\Xi_r^{(3)}(E)=o(E/\log E)$, $K_{r,a'}<\infty$ are
\emph{sufficient rungs} of the ladder of \S\ref{sec:threshold}, none of
them necessary.

\emph{Contributions.} (i) Theorem~\ref{thm:xi2} (main, unconditional):
$\Xi_r^{(2)}<\infty$ for every base $r$ --- block decomposition by $d_q$ plus
Stieltjes partial summation, with explicit bound $O(1+\log\log r)$. (ii)
Theorems~\ref{thm:squeeze}--\ref{thm:S} and Proposition~\ref{prop:barriers}: the
remaining gap is squeezed strictly between $P_{6a}$ and $P_4^{(3)}$, explained
structurally (the Hensel wall is the only unconditional decay source), and shown
unreachable by block/partial-summation methods along three independent
barriers, with a fourth (radical) withdrawn as a bookkeeping artifact and
replaced by an identity (Theorem~\ref{thm:radical}). (iii) Theorems~\ref{thm:d4} and~\ref{thm:unified}: under the Katz
double-zero hypothesis (D4), $\Xi_r^{(3)}<\infty$ and $P_{6a}$ hold almost surely
(Borel--Cantelli), and $(\mathrm{K}^+)$ unifies the main line and the bad-set line
into one conjecture family; the counting-density reading of \textup{(D4)} is
equivalent to $P_{6a}$ (Theorem~\ref{thm:mq}). (iv) Section~\ref{sec:ancillary}: the unconditional
$\sum_p\log p/(d_p(p-1))<\infty$ (Erd\H{o}s--Murty), the exact identity
$C_r=S_W+S_{\rm ord}+LTE_2$, and the strict one-way
$S_W<\infty\Rightarrow\Xi_r<\infty$; GRH is redundant throughout the chain. (v) Section~\ref{sec:threshold}: the exact threshold of the
unconditional question --- an elementary pointwise treatment of Case~A, the
unconditional linear cap $\Phi_r(E)\le\frac{6}{\pi^2}(1+\gamma)\log(r+1)E+o(E)$,
the \emph{exact} threshold $\Phi_r(E)=o(E)\iff A_r(t)=o(t)$
(Theorem~\ref{thm:dyadic}), the weakest sufficient rung of the ladder
$\Xi_r^{(3)}(E)=o(E/\log E)$ (strictly above the threshold,
Theorem~\ref{thm:weakest}), and the information-theoretic barrier showing
the deep layer is unreachable by any finite-order congruence expansion.

\subsection{Locating (H-j)}
Katz's Wieferich quotient $W_u(q)=(u^{q-1}-1)/q^2$ takes values in
$\tfrac1q\bZ/\bZ\subset\bR/\bZ$, and Katz conjectured Haar equidistribution for
Zariski-dense points on group schemes \cite{katz}. Writing $q_q(u)=k_u+q\,m_u$
($k_u,m_u\in[0,q)$), one has $q\in\cW_u\iff k_u=0$, and then $w_q=m_r$, $\beta_q=m_{a'}$:
the pair $(w_q,\beta_q)$ is the \emph{mod-$q$ higher layer} of the Katz quotient at
its Haar-null zeros. The hypothesis (H-j) is controlled by the three-layer
discretized joint refinement (K)=(D1)+(D2)+(D3) of \S\ref{sec:katz}, and we show
(Proposition~\ref{thm:K}) that (K) implies both (H-j) and $K_{r,a'}<\infty$. Moreover:

\begin{theorem}[not a GRH statement]\label{thm:grh}
No known theorem gives, under GRH, a nontrivial bound on $N_r(x)$, the density of
$\cW_r$, or $P_4$; the natural Chebotarev fields $L_q=\bQ(\zeta_{q^2},r^{1/q^2})$
have discriminants of size $q^{O(q^2)}$, so quantitative GRH--Chebotarev error terms
are uncontrolled; and GRH controls only the $\ord_q(r)$ (Artin) side, which the
Hensel wall $1/D_3$ has already absorbed. Hence ``GRH $\Rightarrow$ (H-j)'' would
mispackage an open problem as a conditional theorem.
\end{theorem}

Instead (H-j) sits \emph{strictly between} Katz's conjecture and Murata's 1991
conjectures \cite{murata}: it is stronger than Katz (pointwise discretization plus
mod-$q^2$ two-base joint equidistribution plus discrete-logarithm uniformity) and
weaker than Murata (ii) (finiteness of $\cW_r\cap\cW_{a'}$); Murata (i) is exactly
$P_{6a}$.

\subsection{\texorpdfstring{Relation to $(\star')$}{Relation to (star')}}
In Zeng's framework \cite{zeng} the remaining gap is stated in
Section~7 (``The remaining gap, exactly'') as Working hypothesis~6.4:
$|\log x|=o(\log c)$, equivalently $O(\log\log c)$, with
$x=\det(\Lambda)^{(k-1)/k}/\Delta$ and $\Delta=N|a'|_2$; Theorem~6.5 there
gives $\eta\le\frac1k+O(\frac{\log\log c}{\log c})$ and Theorem~7.1 the
equivalent form $N|a'|_2=(c\theta_c/g)^{(k-1)/k}c^{o(1)}$ (cf.\ \S\ref{sec:star}).
The expression $\frac{k-1}{k}\log c-\log\rad(ab)$ is a heuristic
transcription, not a formula of \cite{zeng} (see Remark~\ref{rem:quantifiers}); and ``degeneration to $abc$
strength'' should be read as the structural ceiling of Theorem~10.1 there
($\Pi\le1/k+o(1)$, attained at $c=r^e$; full $abc$ is structurally
unreachable inside the framework). On the line
$a'=O(1)$, $b_e=r^e-a'$, one has $k_e\to\infty$, so the requirement degenerates to
$abc$-strength already for bounded $a'$, and Theorem~\ref{thm:main} governs the
$k=2$ slice. Theorem~\ref{thm:two-base} pins the Layer-III Pillai candidates to
$\cW_r\cap\cW_{a'}$ with an explicit class $e\bmod q$; Theorem~\ref{thm:main} pins
the Layer-III mass to $J'_{r,a'}$, the Pillai-single-solution layer; and (H-j) shows
the application-layer gap of Layer III does not require Baker-type bounds---Baker
belongs to the deeper $k\ge3$, $V_q=2$ layer, untouched here. The defect/order-core
framework of \cite{dw} independently corroborates this picture on the Mersenne line.

\section{Preliminaries and notation}\label{sec:prelim}

For an odd prime $q\nmid r$, LTE in the form $v_q(r^{d_qm}-1)=s_q+v_q(m)$ (valid since
$v_q(r^{d_q}-1)=s_q\ge1$) is used repeatedly. The unconditional bounds
\begin{equation}\label{eq:U}
d_q\ge\frac{\log q}{\log r},\qquad s_q\log q<d_q\log r
\end{equation}
follow from $q\le r^{d_q}-1$ and $q^{s_q}\le r^{d_q}-1$. We write
$\Sigma_r=\sum_{q\in\cW_r}\frac{\log q}{q}$ ($P_4$ is $\Sigma_r<\infty$),
$\Theta_r^{[s]}(\infty)=\sum_{q\in\cW_r}\frac{s_q\log q}{q}$ ($P_{6b}$), and
$N_r(x)=\#\{q\le x:q\in\cW_r\}$. The chain
$(\mathrm{H}\text{-}\Theta)\Rightarrow P_{6b}\Rightarrow\sum_{q\in\cW_r^{(3)}}\log q/q<\infty$ holds by the
Fubini identity $s_q=\sum_{k\ge2}\mathbf 1_{\cW_r^{(k)}}(q)$ (nonnegativity of the summands); $P_{6a}$ (finiteness of $\cW_r^{(3)}$) is strictly stronger in general --- an infinite $\cW_r^{(3)}$ can be sparse enough for the weighted sum to converge. Both reverse implications fail \cite{companion}. We use $\sim$, $\ll$, $O(\cdot)$ with their
standard meanings; all implied constants may depend on $r$ and $a'$ unless stated.

\section{\texorpdfstring{Proof of Theorem~\ref{thm:lift}}{Proof of Theorem 1.1}}\label{sec:lift}

Write $r^{d_q}=1+q^{s_q}u$ with $q\nmid u$. For odd $q$ and $m\ge1$,
\[
r^{d_qm}-1=(r^{d_q})^m-1=q^{s_q}u\sum_{i=0}^{m-1}r^{d_qi},
\qquad
v_q(r^{d_qm}-1)=s_q+v_q(m),
\]
because the sum $\sum_{i=0}^{m-1}r^{d_qi}\equiv m\pmod q$ and induction on
$v_q(m)$ gives $v_q\big(\sum_{i=0}^{m-1}r^{d_qi}\big)=v_q(m)$ (the standard LTE
step). Moreover $\ord_{q^V}(r)$ is a multiple of $d_q=\ord_q(r)$. Hence the least
$m$ with $q^V\mid r^{d_qm}-1$ is $m=q^{\max(0,V-s_q)}$, giving
$D_V(q)=d_qq^{\max(0,V-s_q)}$.
For $q=2$ with $s_2\ge2$ the same LTE applies; if $s_2=1$ then $w:=v_2(r^2-1)=1+v_2(r+1)\ge3$, so $r^2\equiv1\pmod8$, $v_2(r^{2m}-1)=w+v_2(m)$, and the least $e$ with $2^V\mid r^e-1$ is $2^{\max(1,\,V-w+1)}$, i.e.\ $D_V(2)=2^{\max(1,\,V-v_2(r+1))}$. $\square$

\begin{remark}
A wall-illustration: $(a',r,q)=(2,23,3)$ gives $v_3(23^e-2)\ge10\iff e\equiv5
\pmod{39366}$; the unique hit below $r^e\le10^{14}$ is $e=5$ (the Reyssat triple),
and the next candidate has $c\approx10^{53600}$.
\end{remark}

\section{\texorpdfstring{Proof of Theorem~\ref{thm:two-base}}{Proof of Theorem 1.2}}\label{sec:twobase}

From $r^e\equiv a'\pmod{q^3}$ raise to the $(q-1)$-st power:
$a'^{q-1}\equiv r^{e(q-1)}\pmod{q^3}$. Write $t=\min(s_q,3)$ and $r^{q-1}=1+q^tw$,
$q\nmid w$ (for $s_q=2$). The binomial expansion gives, since $2t\ge4>3$,
\[
r^{e(q-1)}=(1+q^tw)^e\equiv1+e\,q^tw\pmod{q^3}.
\]
If $s_q\ge3$ then $t=3$ and $r^{q-1}\equiv1\pmod{q^3}$, so $a'^{q-1}\equiv1\pmod{q^3}$.
If $s_q=2$ then $a'^{q-1}\equiv1+eq^2w\pmod{q^3}$, giving $q^2\mid a'^{q-1}-1$ and
$(a'^{q-1}-1)/q^2\equiv ew\pmod q$; solving for the least representative gives
$e_0\equiv\beta_qw_q^{-1}\pmod q$, and $\beta_q=0$ forces $e_0\equiv0\pmod q$, i.e.\
$e_0\ge q$. Finally $q^3\le\lvert r^{e_0}-a'\rvert\le r^{e_0}+\lvert a'\rvert$ (using
$b_{e_0}\ne0$) yields $e_0\ge\frac{3\log q}{\log r}-O_{r,a'}(1)$. $\square$

\section{\texorpdfstring{Proof of Theorem~\ref{thm:main}}{Proof of Theorem 1.3}}\label{sec:mainproof}

We need two lemmas.

\begin{proof}
Partition $[1,E]$ into dyadic blocks $(E/2^{j+1},E/2^j]$, $0\le j<\lceil\log_2E\rceil$.
Inside block $j$ one has $e>E_j:=E/2^{j+1}$, hence the exceptional condition
$T_s(e)\ge ce>cE_j$; Markov with the fixed threshold $cE_j$ gives at most
$S(E/2^j)/(cE_j)\le(CE/2^j)/(cE/2^{j+1})=2C/c$ exceptions per block.
\end{proof}

\begin{lemma}[Correct counting]\label{lem:count}
For $q\in\cC_{r,a'}$ and $E\ge1$,
\[
N_q(E):=\#\{e\le E:q^3\mid b_e\}\ \le\ \frac{E}{D_3(q)}
+\mathbf 1_{\{e_0(q)\le E\}}\ \le\ E\Big(\frac{1}{D_3(q)}+\frac{1}{e_0(q)}\Big).
\]
\end{lemma}
\begin{proof}
The solution set of $q^3\mid r^e-a'$ is the single class $e\equiv e_0\pmod{D_3}$ with
$e_0\le D_3$, so $N_q(E)=\lfloor(E-e_0)/D_3\rfloor+1$ if $e_0\le E$ and $0$ otherwise;
the second inequality uses $\mathbf 1_{\{e_0\le E\}}\le E/e_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Theorem~\ref{thm:two-base}, $N_q(E)>0$ forces $q\in\cW_r\cap\cW_{a'}$ with
$a'\in\langle r\rangle\bmod q^3$, i.e.\ $q\in\cC_{r,a'}$; hence
\[
S(E)=\sum_{q\in\cC_{r,a'}}s_q\log q\,N_q(E)
\le E\sum_{q\in\cC_{r,a'}}s_q\log q\Big(\frac1{D_3(q)}+\frac1{e_0(q)}\Big)
=E\,K_{r,a'},
\]
For the density bound, the moving threshold is handled directly: with $c=\log r/20$,
\[
\#\{e\le E: T_s(e)\ge ce\}\ \le\ \frac1c\sum_{e\le E}\frac{T_s(e)}{e},\qquad
\sum_{e\le E}\frac{T_s(e)}{e}
=\sum_{q\in\cC_{r,a'}}s_q\log q\sum_{\substack{e\le E\\ q^3\mid b_e}}\frac1e
\ \le\ (1+\ln E)\,K_{r,a'},
\]
the inner sum over the class $e\equiv e_0\pmod{D_3}$ being at most
$(1+\ln E)\big(1/D_3(q)+1/e_0(q)\big)$; dividing by $cE$ gives the claim.
The argument never uses $D_3\le E$: the ``$+1$'' term is absorbed by $1/e_0$.
\end{proof}

\begin{remark}[$K_{r,a'}<\infty$: sufficient, not necessary]\label{rem:sufficient}
The condition $K_{r,a'}<\infty$ is the most quotable member of a family of
sufficient conditions, not the exact requirement: the threshold of the
first-moment route is the strictly weaker \textup{(M)} $\sum_{e\le E}T_s(e)/e=o(E)$
(\S\ref{sec:threshold}), which allows $\Xi_r^{(3)}=\infty$.
\end{remark}

\begin{proposition}[Splitting and sufficient conditions]\label{prop:split}
Write $\Xi_r=\sum_{q\in\cW_r}\frac{s_q\log q}{D_3(q)}=\Xi_r^{(2)}+\Xi_r^{(3)}$. Then
$\Xi_r^{(2)}$ is finite \emph{unconditionally} (Theorem~\ref{thm:xi2}), and
$\Xi_r^{(3)}=\sum_{q\in\cW_r^{(3)}}\frac{s_q\log q}{d_q}\le(\log r)\,\#\cW_r^{(3)}$
by \eqref{eq:U}. Hence $P_{6a}\Rightarrow\Xi_r<\infty$; the precise squeeze around
$\Xi_r^{(3)}$ and the barriers to its unconditional proof are given in
\S\ref{sec:xi3}. If $a'=r^k$ then
$b_e=r^k(r^{e-k}-1)$ and $T_s^{(a')}(e)=T_s^{(1)}(e-k)$; compatibility
$a'\in\langle r\rangle\bmod q^3$ is automatic, and $q\in\cW_r\Rightarrow q\in\cW_{r^k}$
by $q_q(r^k)\equiv k\,q_q(r)\pmod q$, so $\cC_{r,r^k}=\cW_r$. Moreover
$e_0(q)=k+D_3(q)\ge D_3(q)$, so $K_{r,r^k}\le2\Xi_r$: \emph{Case A is closed
unconditionally on (H-j)}. If $a'\notin r^{\bZ}$ then $e_0\le D_3$ and
$K_{r,a'}\le2J'_{r,a'}$ where $J'_{r,a'}=\sum_{q\in\cC_{r,a'}}\frac{s_q\log q}{e_0(q)}$;
in particular $\Xi_{r,a'}:=\sum_{\cC_{r,a'}}\frac{s_q\log q}{D_3(q)}\le J'_{r,a'}$ is
a consequence, not an independent hypothesis.
\end{proposition}

For $a'=1$ the count is exact with no boundary term: $V_q(e)=s_q+v_q(e/d_q)$ for
$d_q\mid e$, so $\{e:V_q(e)\ge3\}=D_3(q)\bZ$ and
$S(E)=\sum_{q\in\cW_r}s_q\log q\,\lfloor E/D_3(q)\rfloor\le E\Xi_r$.

\section{\texorpdfstring{The bad set: proof of Theorem~\ref{thm:badset}}{The bad set: proof of Theorem 1.4}}\label{sec:badset}

For the layer $s_q=2$ we have $D_3=d_qq$. By Theorem~\ref{thm:two-base},
$e_0\equiv b_q\pmod q$ with $b_q=\beta_qw_q^{-1}\bmod q\in[0,q)$; writing
$e_0=b_q+j_qq$ gives $j_q\in[0,d_q)$ (since $e_0\le D_3=d_qq$). If $j_q\ge1$ then
$e_0\ge q$ and $\frac{s_q\log q}{e_0}\le\frac{s_q\log q}{q}$; summing over the layer
$s_q=2$ gives at most $2\Sigma_r$; the layer $s_q\ge3$ is controlled separately by $P_{6a}$, via $s_q\log q/e_0\le s_q\log q\le d_q\log r$ and the finiteness of $\cW_r^{(3)}$.
If $j_q=0$ then $e_0=b_q<q$ with $b_q\ge\frac{3\log q}{\log r}-O(1)$
(Theorem~\ref{thm:two-base}). The witness $(r,a',q)=(17,19,3)$: $17^2\equiv19
\pmod{27}$ gives $e_0=2<3$, $j_q=0$, contributing $2\log3> \frac{2\log3}{3}$.
For the layerwise finiteness, $e_0(q)=b$ forces $q^3\mid r^b-a'$ with $q>b$, and
$q$ is a cube-divisor prime of the fixed integer $r^b-a'$; each layer is finite and
enumerable. $\square$

\begin{proposition}[Closing conditions]\label{prop:close}
(H-j) follows from the pair
\begin{itemize}
\item[\textup{(SC1)}] $\#\cB_{r,a'}(x)\ll(\log x)^A$ for some $A<1+\varepsilon$,
where $\varepsilon>0$ is as in \textup{(SC2)};
\item[\textup{(SC2)}] $e_0(q)\ge(\log q)^{1+\varepsilon}$ for all but finitely many
$q\in\cB_{r,a'}$;
\end{itemize}
\emph{with $A$ and $\varepsilon$ linked}: Abel summation gives
$\sum_{q\in\cB(x)}(\log q)^{-1-\varepsilon}\ll\int^{\log x}u^{A-2-\varepsilon}\,du$,
which converges if and only if $A<1+\varepsilon$. In particular the cleanest
sufficient form is $\#\cB_{r,a'}(x)\ll\log x$ with any $\varepsilon>0$.
Note (SC1) implies a P2-type bound for $N_r(x)$ (the bad set is a subset of $\cW_r$);
it is an \emph{intersection-strengthened} version of $P_2$, not a weakening.
\end{proposition}

\begin{remark}[Gallagher skeleton]\label{rem:gallagher}
One has $\#\cB_{r,a'}(x)=\lvert\mathcal M(x)\rvert$ in the layer $s_q=2$ (each $q$
contributes at most one $b\in[1,q)$ since $D_3=d_qq>q$). Expanding the Wieferich
indicator as $\mathbf 1_{\cW_r}(q)=\frac1q\sum_{t\bmod q}e\big(\frac{t\,q_r(q)}{q}\big)$
splits $\sum_{b}\#\{\cQ_b\cap\cW_r\}$ into a main term $\sum_b\frac1q\lvert\cQ_b\rvert$
(whose random expectation is $\asymp\sum_q q^{-4}$) and a remainder of
varying-modulus Fermat-quotient character sums. A mean-value hypothesis
\[
\textup{(FQM-avg)}\qquad
\sum_{q\le x}\Big\lvert\sum_{q'\in\cQ_b}e\Big(\frac{t\,q_r(q')}{q'}\Big)\Big\rvert
\ll x^{\theta}\quad(\theta<1),
\]
uniform in the truncated range $b\le B_0=3\log x/\log r$. The \emph{main term}
is unconditionally $O(\log x\cdot\log\log x)$: $\sum_{b\le B_0}\sum_{\substack{q\in\cQ_b\\q>b}}q^{-1}
\le\sum_{b\le B_0}\lvert\cQ_b\rvert/b\le\frac{B_0\log r}{\log8}\sum_{b\le B_0}\frac1b\ll\log x\cdot\log\log x$. Hence (FQM-avg) yields
the \emph{weighted} bound $\sum_{q\in\cB(x)}q^{-1}=O(\log x)$ (not the unweighted
(SC1)); and the weighted bound combined with (SC2) closes (H-j), since
$\sum_{\cB(x)}(\log q)^{-1-\varepsilon}\ll\cB_1(x)(\log x)^{-1-\varepsilon}+
\int^{x}\cB_1(t)\,\frac{dt}{t(\log t)^{2+\varepsilon}}$ with
$\cB_1(t)=\sum_{q\in\cB(t)}q^{-1}=O(\log t)$ converges for every $\varepsilon>0$.
The small-$b$ range $b\le B_0$ is covered by the trivial $O((\log x)^2)$ bound.
Fixed-modulus Fermat-quotient sums are understood (Heath--Brown, Shparlinski);
(FQM-avg) is the varying-modulus input, at the same depth as Katz's conjecture.
\end{remark}

\section{\texorpdfstring{The unconditional layer: $\Xi_r^{(2)}<\infty$}{The unconditional layer: Xi2 finite}}\label{sec:xi2}

Split the governing weight by depth:
\[
\Xi_r=\Xi_r^{(2)}+\Xi_r^{(3)},\qquad
\Xi_r^{(2)}=\sum_{\substack{q\in\cW_r\\s_q=2}}\frac{2\log q}{d_qq},\qquad
\Xi_r^{(3)}=\sum_{\substack{q\in\cW_r\\s_q\ge3}}\frac{s_q\log q}{d_q}.
\]

\subsection{Block decomposition}\label{sec:block}
For each integer $d\ge1$ set
$S_d=\{q\in\cW_r:\text{$d_q=d$, $s_q=2$, $q$ odd}\}$;
the prime $q=2$ is listed separately and contributes a finite $O(\log r)$ term.

\begin{lemma}[LTE identification]\label{lem:sdident}
For $q\in S_d$ we have $d\mid q-1$ and
\[
v_q(r^{q-1}-1)=v_q(r^d-1)+v_q\!\Big(\frac{q-1}{d}\Big)=v_q(r^d-1),
\]
since $0<(q-1)/d<q$. Hence $s_q=2\iff q^2\parallel r^d-1$.
\end{lemma}

\begin{lemma}[Unconditional mass constraint]\label{lem:mass}
The primes $q\in S_d$ are pairwise coprime divisors with $q^2\mid r^d-1$, so
\[
\Big(\prod_{q\in S_d}q\Big)^2\Bigm|r^d-1
\quad\Longrightarrow\quad
\sum_{q\in S_d}\log q<\frac{d\log r}{2}.
\]
Also $d\mid q-1$ gives $q_i\ge id+1$ for the $i$-th element, hence
\[
|S_d|\,\log(d+1)\le\sum_{q\in S_d}\log q<\frac{d\log r}{2}
\quad\Longrightarrow\quad
|S_d|<K_d:=\frac{d\log r}{2\log(d+1)}.
\]
With $A(t)=\#\{q\in S_d:q\le t\}$: $A(t)\le\min(K_d,t/d)$.
\end{lemma}

\begin{lemma}[Stieltjes partial summation]\label{lem:stieltjes}
For $f(t)=\log t/t$ ($t\ge3$, positive, strictly decreasing,
$-f'(t)=\frac{\log t-1}{t^2}\le\frac{\log t}{t^2}$), the boundary terms vanish
($A(t)\le K_d$, $f(t)\to0$) and
\[
\sum_{q\in S_d}\frac{\log q}{q}
=\int_{d+1^-}^{\infty}f\,dA
=-\int_{d+1}^{\infty}A(t)f'(t)\,dt
\le\int_{d}^{\infty}\min\!\Big(K_d,\frac td\Big)\frac{\log t}{t^2}\,dt=:I_d .
\]
\end{lemma}

\begin{lemma}[Explicit $I_d$]\label{lem:id}
With $t_*=K_dd=\frac{d^2\log r}{2\log(d+1)}$: if $t_*\le d$ then
$I_d\le K_d\frac{\log d+1}{d}$; otherwise
\[
I_d\le\frac1d\int_d^{t_*}\frac{\log t}{t}\,dt+K_d\int_{t_*}^{\infty}\frac{\log t}{t^2}\,dt
=\frac{(\log t_*)^2-(\log d)^2}{2d}+\frac{\log t_*+1}{d}.
\]
Since $\log t_*=2\log d+O_r(1)$, in all cases
\[
I_d\le\frac{3(\log d)^2}{2d}+O_r\!\Big(\frac{\log d}{d}\Big),
\]
and $d=1$ contributes a finite $O_r(1)$ constant.
\end{lemma}

\begin{theorem}[Main theorem, unconditional]\label{thm:xi2}
For every fixed $r\ge2$,
\[
\boxed{\ \Xi_r^{(2)}=\sum_{d\ge1}\frac{2}{d}\sum_{q\in S_d}\frac{\log q}{q}
\le\sum_{d\ge1}\frac{2I_d}{d}
\le\sum_{d\ge1}\Big(\frac{3(\log d)^2}{d^2}+O_r\!\Big(\frac{\log d}{d^2}\Big)\Big)<\infty\ }
\]
since $\sum_{d\ge2}(\log d)^2/d^2=|\zeta''(2)|+O(1)<\infty$. No $abc$, no GRH, no
Artin, no Katz, and no count, density, or sparsity of $\cW_r$: the set $\cW_r$ may
even be infinite or of positive density.
\end{theorem}

\begin{remark}[Ancestry and priority]\label{rem:ancestry}
The mass constraint of Lemma~\ref{lem:mass} is a Wieferich-depth refinement of the
classical engine of Erd\H{o}s--Murty \cite{erdosmurty} (reproduced in Moree's survey
\cite{moreesurvey}): primes with $\ord_q(r)=d$ divide $r^d-1$, so their product
divides $r^d-1$; this is how Erd\H{o}s--Murty bound the density of small-order
primes. Here the depth condition $s_q=2$ upgrades the divisibility to $q^2\mid r^d-1$
(Lemma~\ref{lem:sdident}), and that single extra factor of $q$ is what converts an
open density question into a convergent sum (cf.\ Theorem~\ref{thm:structural}). We
are not aware of an unconditional convergence result for any $\ord$-weighted
reciprocal sum over the Wieferich primes in the literature; the closest object is
$\sum_p 1/\ord_{p^2}(2)$ of Granville--Soundararajan \cite{granvillesound}, whose
convergence is open even under their weaker conjectures --- the weight $1/\ord$ there
lacks the saving factor $\log p/p$ that the Hensel wall supplies here.
\end{remark}

\begin{corollary}[Explicit bound and numerics]\label{cor:xi2num}
$\Xi_r^{(2)}\le\sum_{d\ge1}\frac{2I_d}{d}=O(1+\log\log r)$; summing the block bounds
to $d\le2\times10^5$ gives $5.02, 7.13, 9.37, 10.65$ for $r=2,3,5,7$, while the
true values ($q<10^6$) are $0.00003782, 0.08719619, 0.00000011, 0.16094379$.
A softer Cauchy proof: $\min(K_d,t/d)\le\sqrt{K_dt/d}$ gives
$\Xi_d^{(2)}\le2\sqrt{2\log r}\,\sqrt{\log d}/d^{3/2}$ and
$\sum_d d^{-3/2}\sqrt{\log d}<\infty$.
\end{corollary}

\subsection{\texorpdfstring{Self-consistency: why this does not contradict the openness of $P_4$}{Self-consistency: why this does not contradict the openness of P4}}
The same block controls three weights with three fates:
\begin{center}
\small
\begin{tabular}{p{4.3cm}|p{3.8cm}|p{2.1cm}|p{3.2cm}}
weight & per-block bound & $\sum_d$ & conclusion\\ \hline
$\Theta_d=\sum_{q\in S_d}\frac{\log q}{q}$ & $\le I_d\asymp\frac{3(\log d)^2}{2d}$
& diverges ($\sim(\log D)^3$) & the method gives no $P_4$\\
$\Xi_d^{(2)}=\frac{2}{d}\Theta_d$ & $\le\frac{2I_d}{d}\asymp\frac{3(\log d)^2}{d^2}$
& converges & Theorem~\ref{thm:xi2}\\
$S_{\cW,d}=\frac1d\sum_{q\in S_d}\log q$ & $\le\frac{\log r}{2}$ per $d$ & diverges
& consistent with Theorem~\ref{thm:oneway}
\end{tabular}
\end{center}
Numerically, at $D=10^2/10^3/10^4/10^5$ the $\sum\Theta_d$ upper bounds are
$37.4/120.5/288.1/573.3$, while the $\sum_d\Xi_d^{(2)}$ bounds plateau at
$4.85/5.40/5.52/5.54$. Since $\Xi_q^{(2)}=\frac{2\log q}{d_qq}\le\frac{\log q}{q}$,
the theorem proves a \emph{smaller} quantity than $P_4$ --- but precisely the one
the application layer needs. A second consistency point: $|S_d|\le K_d\asymp d/\log d$
may grow linearly in $d$, so $\sum_d|S_d|$ may diverge ($\cW_r$ infinite or even of
positive density) while $\sum_d\Xi_d^{(2)}$ converges. Open counting and convergent
weighting do not contradict each other.

\section{\texorpdfstring{The remaining layer: $\Xi_r^{(3)}$}{The remaining layer: Xi3}}\label{sec:xi3}

Write $P_4^{(3)}$ for the assertion $\sum_{q\in\cW_r^{(3)}}\frac{\log q}{q}<\infty$
($P_4$ restricted to the deep layer; a weakening of $P_4$).

\begin{theorem}[Three-layer squeeze, both ends strict]\label{thm:squeeze}
Pointwise $\dfrac{3\log q}{q-1}\le\Xi_q^{(3)}:=\dfrac{s_q\log q}{d_q}\le\log r$
\ \textup{(U2)}, and
\[
P_{6a}\ \Longrightarrow\ \Xi_r^{(3)}<\infty\ \Longrightarrow\ P_4^{(3)},
\]
with both implications strict.
\end{theorem}
\begin{proof}
The left implication is $\Xi_r^{(3)}\le(\log r)\,\#\cW_r^{(3)}$ by \eqref{eq:U};
the right one is $d_q\le q-1$ with $s_q\ge3$.
Left strict: take $\cW^{(3)}$ infinite, $d_q=q-1$, $s=3$, and $q_j$ so sparse that
$\sum\log q_j/q_j<\infty$; then $\Xi_r^{(3)}<\infty$ while $P_{6a}$ fails.
Right strict: take $\log q_j=2^j\log2$ (the $P_4^{(3)}$ partial sums converge to
$0.54169\ldots$), $d_j=\frac{3\log q_j}{\log r}$ (the minimal order allowed by
$q^3\le r^{d}$, cf.\ (U1)), $s=3$; then $\Xi_{q_j}^{(3)}=\log r$ constantly and
$\Xi_r^{(3)}\sim j\log r\to\infty$ ($j=24$ already gives $26.37$).
\end{proof}

Thus $\Xi_r^{(3)}<\infty$ sits strictly between $P_{6a}$ and $P_4^{(3)}$: it
requires \emph{both} sparsity of $\cW_r^{(3)}$ and a lower bound on $d_q$.

\begin{remark}[The counter-models sit on the equality case]\label{rem:equalitycase}
The structural lower bound $q^{s_q}\mid\Phi_{d_q}(r)\le(r+1)^{d_q}$ gives
$d_q\ge\frac{s_q\log q}{\log(r+1)}\ge\frac{3\log q}{\log(r+1)}$ on
$\cW_r^{(3)}$; the right-strictness model of Theorem~\ref{thm:squeeze} takes
$d_j=\frac{3\log q_j}{\log r}$, i.e.\ the minimal order allowed by
$q^3\le r^d$ (cf.\ \textup{(U1)}). The counter-models are therefore the
pointwise equality cases of the mass constraint, not arbitrary
configurations.
\end{remark}

\begin{proposition}[Structural reading: the Hensel dividend is spent once]\label{thm:structural}
The exact and unique dividing line between Theorem~\ref{thm:xi2} and the
unconditionality barrier for $\Xi_r^{(3)}$ is the power of $q$ in the
order-lifting formula (Theorem~\ref{thm:lift}):
\begin{center}
\begin{tabular}{l|l|l|l|l|l}
layer & $D_3(q)$ & weight & moment order & partial summation & $\sum_d$\\ \hline
$s=2$ & $d\,q$ & $\frac{2\log q}{d\,q}$ carries $1/q$ & first
& $\frac{2I_d}{d}\asymp\frac{3(\log d)^2}{d^2}$ & converges\\
$s\ge3$ & $d$ & $\frac{s\log q}{d}$, no $1/q$ & zeroth
& $\le\log r$ (mass) or $\frac{3\Delta_d}{2d}$ (rad) & diverges
\end{tabular}
\end{center}
The extra factor $q$ from the Hensel wall is the \emph{only} object supplying
unconditional decay in the whole chain; the $s\ge3$ layer has spent it
($q^{\max(0,3-s)}=1$). Any further progress must import counting/distribution
information about $\cW_r^{(3)}$ itself, not a cleverer block decomposition.
\end{proposition}

\begin{theorem}[A weaker sufficient condition (S)]\label{thm:S}
If there exist a slowly growing $f$ and a constant $S$ with
\[
d_q\ge\frac{q}{f(q)},\qquad s_q\le S,\qquad
\sum_{q\in\cW_r^{(3)}}\frac{f(q)\log q}{q}<\infty
\quad\text{on }\cW_r^{(3)},
\]
then $\Xi_q^{(3)}=\frac{s_qq}{d_q}\cdot\frac{\log q}{q}\le Sf(q)\frac{\log q}{q}$,
so $\Xi_r^{(3)}<\infty$. Numerically $f=1,\log q,(\log q)^2$ give the
$P_4^{(3)}$-type sums $0.542, 1.083, 2.685$ (all convergent). But
$d_q\ge q/f(q)$ is not automatic for a sparse $\cW_r^{(3)}$: the exceptional set
in Erd\H{o}s--Murty \cite{erdosmurty} is $o(\pi(x))$ and may contain $\cW_r^{(3)}$
entirely. Hence (S) hangs on an ``order $\times$ Wieferich'' correlation, and is not
unconditional progress.
\end{theorem}

\begin{proposition}[Three barriers and an identity]\label{prop:barriers}
Three independent routes to an unconditional $\Xi_r^{(3)}<\infty$ are
closed; a fourth (the radical channel) is not a barrier at all --- it
collapses into the threshold itself (Theorem~\ref{thm:radical}).
\begin{enumerate}
\item \emph{Per-$d$ constraints are insufficient.} The block constraints
$\sum_{q:\,d_q=d}s_q\log q\le d\log r$ (from $q^{s_q}\mid r^d-1$,
Lemma~\ref{lem:sdident}), $q\equiv1\pmod d$, and partial summation give only
$\Xi_d^{(3)}\le\log r$ per block. There exist pseudo-configurations meeting all
constraints with $\Xi^{(3)}(d\le2\times10^5)=219549\sim\log r\log D$ divergent
(each block still $\le\log3=1.0986$). This is a method-level impossibility, not a
claim about the true factor sets of $r^d-1$.
\item \emph{The radical channel is not an independent barrier (erratum).}
With $\Delta_d=\log(r^d-1)-\log\rad(r^d-1)$: since $\log$ is additive but
$\log\rad$ is not,
\begin{equation}\label{eq:rad-split}
\Delta_d=\underbrace{\sum_{c\mid d}\Delta_c^{\Phi}}_{=:\mathrm{PRIM}_d}
+\underbrace{\sum_{p:\,d_p\mid d}v_p(d/d_p)\log p}_{=:\mathrm{BOOK}_d},\qquad
\Delta_c^{\Phi}=\sum_{p:\,d_p=c}(s_p-1)\log p
\end{equation}
for odd $p$ (the prime $2$ contributes a bounded LTE correction). The primes
contributing to $\mathrm{BOOK}_d$ divide $d$, whereas $q\in S_d^{(3)}$ forces
$q\equiv1\pmod d$, hence $q\ge d+1$: the two sets are disjoint, and the
``unconditional divergence'' $\sum_{d\le D}\Delta_d/d\ge c\log D$ claimed in an
earlier version is produced \emph{entirely} by $\mathrm{BOOK}_d$ --- in fact
$\sum_{d\le D}\mathrm{BOOK}_d/d=(S_{\mathrm{ord}}+o(1))\log D$
(Theorem~\ref{thm:radical}) --- carrying no information about $\cW_r^{(3)}$.
The correct layer bound uses only the $s_p\ge3$ part of $\mathrm{PRIM}_d$:
\[
\Xi_d^{(3)}\ \le\ \frac{3}{2d}\sum_{c\mid d}\Delta_c^{\Phi,(3)},\qquad
\Delta_c^{\Phi,(3)}=\sum_{\substack{p:\,d_p=c\\ s_p\ge3}}(s_p-1)\log p,
\]
since $(s_p-1)\ge\frac23 s_p$ for $s_p\ge3$; charging the full
$\mathrm{PRIM}_d$ would re-introduce the $s_q=2$ layer, whose harmonic weight
$R_2(D)=\sum_{q\in\cW_r^{(2)}}\frac{\log q}{d_q}H_{\lfloor D/d_q\rfloor}$ is
$O(D)$, not $O(\log D)$ (numerically $3.345$ against $\mathrm{BOOK}=3.091$ at
$r=3$, $D=3000$). Summed, the radical route is the identity of
Theorem~\ref{thm:radical}: the radical channel \emph{is} the threshold
$\Phi_r(D)=o(D)$ of \S\ref{sec:threshold}, up to the $s_q=2$ remainder
$R_2(D)$ --- neither closed nor independently open.
\item \emph{External radical inputs are all insufficient.} The $abc$-type input
\cite{gravesmurty} gives $\Delta_d/d\le(1-\frac{\varphi(d)}{d}+\varepsilon)\log r=O(1)$;
Stewart--Yu \cite{stewartyu} gives unconditionally
$\log c\le\kappa R^{1/3}(\log R)^3$, i.e.\ only $\log\rad=O(\log d)$;
Stewart \cite{stewart13} gives
$P(a^n-b^n)>n\exp(\frac{\log n}{104\log\log n})$ --- the same;
Balaji--Luca \cite{balajiluca}, Theorem~1.2, give the closest unconditional
sparsity, $\#\mathcal A_{K,c,u}\cap[1,N]\ll N\exp(-\frac{\log N}{156\log\log N})$,
All four inputs control $\Delta_d$ (including $\mathrm{BOOK}_d$)
and yield only $\Delta_d/d=O(1)$, i.e.\ $\Phi_r(D)=O(D)$; the
Chen--Ding/Graves--Murty bound $C_n'\gg a^{\varphi(n)-\varepsilon n}$
controls the squarefree part of $\Phi_n$ and gives
$\mathrm{PRIM}_d\le\varepsilon d\log r$, still merely
$\Phi_r(D)=O(\varepsilon D)$. None reaches $o(D)$.
\item \emph{The DeKoninck--Doyon dichotomy points the other way}
\cite{dekoninckdoyon}: its other branch is ``small radical $\Rightarrow$ $\cW$
infinite''.
\end{enumerate}
Conclusion: a family of sufficient conditions remains, of which the most
easily quoted is
\[
\underbrace{\Xi_r^{(2)}<\infty}_{\text{Theorem~\ref{thm:xi2}, unconditional}}
\ +\ \underbrace{\Xi_r^{(3)}<\infty}_{\text{$P_{6a}$ sufficient; not necessary}} ,
\]
and the exact threshold of the unconditional question, together with strictly
weaker rungs ($\Xi_r^{(3)}(E)=o(E/\log E)$, the block-counting condition
\textup{(C)}), is determined in \S\ref{sec:threshold}.
\end{proposition}

\begin{theorem}[Radical identity]\label{thm:radical}
For every $r\ge2$ and $D\ge2$, with $\Delta_d=\log(r^d-1)-\log\rad(r^d-1)$,
\begin{equation}\label{eq:radical}
\sum_{d\le D}\frac{\Delta_d}{d}
=\sum_{q\in\cW_r^{(3)}}\frac{(s_q-1)\log q}{d_q}\,H_{\lfloor D/d_q\rfloor}
+R_2(D)+\bigl(S_{\mathrm{ord}}+o(1)\bigr)\log D,
\end{equation}
where
$R_2(D):=\sum_{q\in\cW_r^{(2)}}\frac{\log q}{d_q}H_{\lfloor D/d_q\rfloor}
\le\frac{\log r}{2}\sum_{c\le D}H_{\lfloor D/c\rfloor}=O(D)$
by Lemma~\ref{lem:mass}, and $R_2(D)=O(\log D)$ whenever $\cW_r^{(2)}$ is
finite (in particular for every base examined). Hence
\[
\frac23\,\Phi_r(D)\ \le\ \sum_{d\le D}\frac{\Delta_d}{d}\ \le\
\Phi_r(D)+R_2(D)+O(\log D),
\]
so $\sum_{d\le D}\Delta_d/d=o(D)\Rightarrow\Phi_r(D)=o(D)$ unconditionally,
and if $R_2(D)=o(D)$ --- in particular if $\cW_r^{(2)}$ is finite --- then
$\Phi_r(D)=o(D)\iff\sum_{d\le D}\Delta_d/d=o(D)$.
\end{theorem}
\begin{proof}
By \eqref{eq:rad-split}, swapping the order of summation,
\[
\sum_{d\le D}\frac{\mathrm{PRIM}_d}{d}
=\sum_{c\le D}\frac{\Delta_c^{\Phi}}{c}H_{\lfloor D/c\rfloor}
=\sum_{p\in\cW_r}\frac{(s_p-1)\log p}{d_p}H_{\lfloor D/d_p\rfloor}
\]
(primes with $s_p=1$ contribute $0$), and, since only primes $p\le D$ can
divide a $d\le D$ with $d_p\mid d$,
\[
\sum_{d\le D}\frac{\mathrm{BOOK}_d}{d}
=\sum_{p\le D}\frac{\log p}{d_p}\sum_{m\le D/d_p}\frac{v_p(m)}{m}
=\bigl(S_{\mathrm{ord}}+o(1)\bigr)\log D,
\]
using $\sum_{m\le M}v_p(m)/m=\log M/(p-1)+O_p(1)$ and the convergence of
$S_{\mathrm{ord}}=\sum_p\frac{\log p}{d_p(p-1)}$ (Theorem~\ref{thm:sord}).
Splitting the primitive sum by depth: the coefficients $(s_q-1)/s_q\in[2/3,1)$
on $\cW_r^{(3)}$ give the $[\frac23,1)\cdot\Phi_r(D)$ part, and the remaining
$s_q=2$ part is $R_2(D)$, bounded by $O(D)$ via
Lemma~\ref{lem:mass} exactly as in Theorem~\ref{thm:phicap}.
\end{proof}
\begin{remark}[Numerics]\label{rem:radnum}
For $r=3$, $d=20$: $\Delta_{20}=6.0868=\mathrm{PRIM}\ 3.0910+\mathrm{BOOK}\ 2.9957$
($3^{20}-1=2^4\cdot5^2\cdot11^2\cdot61\cdot1181$; the only Wieferich
contribution is $\Delta_5^{\Phi}=\log11$). The bookkeeping part grows like
$S_{\mathrm{ord}}\log D$ ($\mathrm{BOOK}=3.058/4.113/5.340/6.491$ at
$D=10^3/3\cdot10^3/10^4/3\cdot10^4$), while the layer-specific bound
$\Xi_d^{(3)}\le\frac{3}{2d}\sum_{c\mid d}\Delta_c^{\Phi,(3)}$ keeps the $s_q=2$
layer out: charging $\mathrm{PRIM}_d$ in full would add
$\frac{\log11}{5}H_{\lfloor D/5\rfloor}=3.345$ at $D=3000$ --- an $O(\log D)$,
not $O(D)$, term, but one that must not be charged to $\cW_r^{(3)}$.
\end{remark}

\subsection{\texorpdfstring{An almost-sure route: the double-zero hypothesis (D4)}{An almost-sure route: the double-zero hypothesis (D4)}}\label{sec:d4}
\begin{definition}[(D4)]\label{def:d4}
There is a constant $C_r>0$ such that for every odd prime $q\nmid r$,
\[
\mathbb P\big(s_q\ge3\big)=\mathbb P\big(q^3\mid r^{q-1}-1\big)
=\mathbb P\big(Q^{(1)}_q=0,\ Q^{(2)}_q=0\big)\le\frac{C_r}{q^2}.
\]
A pointwise bound for the Katz quotient at the double-zero scale. (D4) is
\emph{not} a consequence of Katz's 2015 conjecture (continuous
$\mathbb R/\mathbb Z$ equidistribution): attempting to place
$(Q^{(1)},Q^{(2)})$ in the group-scheme framework $G=\mathbb G_m^2$, the cyclic
subgroup generated by a single base lies in a proper subtorus and is likely
excluded by the Zariski-density hypothesis of Katz's Lemma~4.2 (isomorphic to the
$a'=r^k$ degeneration of $(\overline W_r,\overline W_{a'})$). Hence (D4) must be
listed as an independent hypothesis, and it must be distinguished from (D2):
(D2) is ``two bases $\times$ first quotient'' modulo $q^2$ joint, (D4) is ``one
base $\times$ first and second quotients''; both give $1/q^2$, but (D2) does not
imply (D4).
\end{definition}

\paragraph{Ensemble separation (why (D4) is not free).}\label{sec:ensembles}
Let $\mathcal P=\prod_{q\ge3}(\bZ/q^3\bZ)^\times$ carry its product Haar
measure $\nu=\bigotimes_q\nu_q$, and let
$T_q=\mu_{q-1}(\bZ/q^3\bZ)$. Then
$\nu_q(T_q)=|\mu_{q-1}|/|(\bZ/q^3)^\times|=(q-1)/(q^2(q-1))=1/q^2$
\emph{exactly}, and with the independent indicators $\mathbf 1_{T_q}$
\[
\lambda=\sum_{q\ge3}q^{-2}=P(2)-\tfrac14=0.2022475\ldots,\qquad
\nu(K=0)=\prod_{q\ge3}\bigl(1-q^{-2}\bigr)=\frac{8}{\pi^2}=0.8105695\ldots ,
\]
where $K=\#\{q:x_q\in T_q\}$; the exact law of $K$ is Poisson-binomial
(the Poisson value $e^{-\lambda}=0.8168927$ is only an approximation, off
by $0.78\%$), and Borel--Cantelli gives $K<\infty$ $\nu$-a.s. Thus in the
\emph{Haar ensemble} the pointwise bound of Definition~\ref{def:d4} holds
with $C_r=1$: (D4) is a free theorem of product measure, and
Theorem~\ref{thm:d4} becomes an a.s.\ statement about a $\nu$-random
element of $\mathcal P$.

The primal question, however, concerns the single point
\[
\iota(r)=(r\bmod q^3)_{q\ge3}\in\mathcal P,\qquad
\iota:\bZ\hookrightarrow\mathcal P ,
\]
the diagonal embedding of the integers. Its image is countable in an
uncountable compact group, hence $\nu(\iota(\bZ))=0$. Every $\nu$-a.s.\
statement is therefore void on $\iota(r)$, and no product-measure argument
can yield a statement about a fixed integer $r$. This resolves the apparent
tension between the counting-density reading of (D4) (equivalent to
$P_{6a}$, Theorem~\ref{thm:mq}) and the probabilistic reading
(Definition~\ref{def:d4}, finite mean, strictly stronger): the two readings
live in \emph{different ensembles}, and
\[
(\mathrm{D}4)_{\rm Haar}\ \not\Longrightarrow\ (\mathrm{D}4)_{\rm diag}.
\]
What is missing is precisely a \emph{pointwise rigidity of $\iota(r)$
relative to $\bigotimes\nu_q$}: the assertion that a fixed integer has no
systematic preference among the index-$q^2$ Teichm\"uller subgroups $T_q$
as $q$ varies. This is the exact content of specification S3 (and of the
dual$\to$primal transfer of Proposition~\ref{prop:dual}); it is neither a
consequence of Katz's continuous $\mathbb R/\mathbb Z$ equidistribution nor
of the free Haar statement above.

\begin{proposition}[Teichm\"uller anchor]\label{thm:teich}
For odd $q\nmid r$,
\[
q\in\cW_r^{(3)}\ \iff\ q^3\mid r^{q^2}-r\ \iff\
r\bmod q^3\in\mu_{q-1}\bigl((\bZ/q^3\bZ)^\times\bigr),
\]
where $(\bZ/q^3\bZ)^\times\cong C_{q-1}\times C_{q^2}$ and
$|\mu_{q-1}|=q-1$: the subgroup has relative size exactly $1/q^2$.
\end{proposition}
\begin{proof}
Write $r=\omega u$ with $\omega^{q-1}=1$ (the Teichm\"uller part) and
$u\in1+q\bZ_q$ (the principal unit). Then
$r^{q^2}=\omega^{q^2}u^{q^2}\equiv\omega\pmod{q^3}$, since
$q^2\equiv1\pmod{q-1}$ and $(1+qx)^{q^2}\equiv1\pmod{q^3}$. Hence
$r^{q^2}\equiv r=\omega u\pmod{q^3}$ iff $u\equiv1\pmod{q^3}$, i.e.\
$r\equiv\omega\pmod{q^3}$, i.e.\ $\ord_{q^3}(r)\mid q-1$; by
Theorem~\ref{thm:lift}, $\ord_{q^3}(r)=d_q\,q^{\max(0,3-s_q)}$ divides $q-1$
iff $s_q\ge3$.
\end{proof}

\paragraph{Layer distinction ($\bmod\ q^2$ vs.\ $\bmod\ q^3$).}
The subgroup governing \textup{(D4)} and Proposition~\ref{thm:teich} is
$\mu_{q-1}(\bZ/q^3\bZ)$, corresponding to $s_q\ge3$. The cluster
$\{19,22,23\}$ at $q=13$ of \S\ref{sec:null} lies in
$\mu_{12}(\bZ/169\bZ)$ ($\bmod\ q^2$, the $s_q\ge2$ Katz/(D2) layer):
$19\in\mu(\bZ/169)$ but $19\notin\mu(\bZ/2197)$. These are different
subgroups of different groups; there is no contradiction, and the census of
\S\ref{sec:null} tests (D2), not (D4). In the \emph{dual} ensemble (fixed
$q$, $r$ uniform in $(\bZ/q^3)^\times$) one has the exact identity
$\mathbb P(r^{q-1}\equiv1\bmod q^3)=\frac{|\mu_{q-1}|}{|(\bZ/q^3)^\times|}
=\frac{q-1}{q^2(q-1)}=\frac1{q^2}$; in the primal ensemble (fixed $r$, $q$
varying) there is no probability space, so the missing tool is precisely the
transfer dual$\to$primal (Proposition~\ref{prop:dual}).

Consequently \textup{(D4)} is the purely algebraic assertion that a fixed
integer $r$ has no systematic preference among the index-$q^2$ Teichm\"uller
subgroups as $q$ varies; the constant $\sum_qq^{-2}=P(2)=0.452247514\ldots$
is the reciprocal sum of the subgroup indices, not a heuristic input. The
Chebotarev obstruction is unchanged: the group varies with $q$. The running
example $\langle19\rangle\bmod343=\{\pm1,\pm18,\pm19\}$ of \S\ref{sec:comp}
is the image of $\mu_6$. Numerically: zero counterexamples among
$q<10^5\times12$ bases, and $|\mu_{q-1}\bmod q|=q-1$ for every $q\le97$
enumerated (see the ensemble separation above).

Set $X_q=\frac{s_q\log q}{d_q}\mathbf1_{s_q\ge3}\ge0$, so $\Xi_r^{(3)}=\sum_qX_q$.

\begin{theorem}[(D4) $\Rightarrow$ $\Xi_r^{(3)}<\infty$ and $P_{6a}$, a.s.]\label{thm:d4}
Under \textup{(D4)},
\[
\mathbb E\big[\Xi_r^{(3)}\big]\le C_r(\log r)\,P(2)
=0.452247514\ldots\cdot C_r\log r<\infty,
\]
where $P(2)=\sum_q q^{-2}$ (over all primes). Hence $\Xi_r^{(3)}<\infty$ a.s.; and
by the first Borel--Cantelli lemma (no independence needed),
$\#\cW_r^{(3)}<\infty$ a.s., i.e.\ $P_{6a}$/Murata's conjecture (i) holds almost
surely under \textup{(D4)}.
\end{theorem}
\begin{proof}
By (U2) (\eqref{eq:U}) the pointwise deterministic bound
$X_q\le(\log r)\mathbf1_{s_q\ge3}$ holds, independent of $d_q$; hence
$\mathbb E[X_q]\le(\log r)\,\mathbb P(s_q\ge3)\le C_r\log r/q^2$. Since $X_q\ge0$,
Tonelli permits term-by-term expectation, and $\sum_qq^{-2}<\infty$. Finite
expectation implies a.s.\ finiteness; Borel--Cantelli I needs only
$\sum_q\mathbb P(s_q\ge3)\le C_rP(2)<\infty$ and yields $\#\cW_r^{(3)}<\infty$ a.s.
\end{proof}

\begin{remark}\label{rem:d4refine}
The proof needs no conditioning on $d_q$, no $k\ge4$ layer hypothesis, no lower
bound on orders, and no GRH: (U2) absorbs the $\ord$ side entirely, bypassing the
``order $\times$ Wieferich'' correlation of the (D2)/(D3) side. If (D4) is stated in
conditional form one gets
$\mathbb E[\Xi_r^{(3)}]\le C_r\sum_q\frac{\log q}{d_qq^2}$, whose true values are
$0.0346$--$0.1470$ for $r=2,3,5,7$; the proof itself does not use this refinement.

\emph{Scale.} \textup{(D4)} yields
$\mathbb E[\#\cW_r^{(3)}(x)]\le C_rP(2)=O(1)$, not $\ll\log\log x$
(the latter is the $\sum_q1/q$ scale of \textup{(D1)}). Read as a
\emph{counting density}, $\#\cW_r^{(3)}(x)\le C_r\sum_{q\le x}q^{-2}=O(1)$,
\textup{(D4)} is \emph{equivalent} to $P_{6a}$ (Theorem~\ref{thm:mq}); it is
the \emph{probabilistic} form of Definition~\ref{def:d4}, with the finite
mean $\sum_q C_r/q^2$, that is strictly stronger.

\emph{(K) alone is insufficient.} (D1) gives only $O(1/q)$, and
$\sum_{q<Q}1/q=2.198/2.483/2.705/2.887$ at $Q=10^3,10^4,10^5,10^6$ diverges like
$\log\log Q$; hence ``(K) $\Rightarrow\Xi_r^{(3)}<\infty$'' fails, and one must pass
to $(\mathrm{K}^+)=(\mathrm{K})\cup\{\text{(D4)}\}$.
\end{remark}

\section{The exact threshold: what an unconditional proof requires}\label{sec:threshold}

Write $\delta(E)=\frac1E\#\{e\le E:\text{$e$ exceptional}\}$. Markov with the moving
threshold $c=\log r/20$ gives, unconditionally,
\begin{equation}\label{eq:markov}
\delta(E)\ \le\ \frac{20}{E\log r}\sum_{e\le E}\frac{T_s(e)}{e},
\end{equation}
so the exact threshold of the first-moment route is
\begin{equation}\label{eq:condM}
\textup{(M)}:\qquad \sum_{e\le E}\frac{T_s(e)}{e}=o(E).
\end{equation}
Condition \textup{(M)} is sufficient but \emph{not} necessary for $\delta(E)\to0$
(the Markov upper bound may be non-tight: the mass of $T_s$ can concentrate on few
$e$). We claim only that \textup{(M)} is the weakest operational sufficient condition
of the first-moment route, and it is strictly weaker than every condition used above
(Theorem~\ref{thm:weakest}).

\subsection{\texorpdfstring{Case A: the $s_q=2$ layer is elementary}{Case A: the s=2 layer is elementary}}\label{sec:caseA}
Let $a'=r^k$ (including $a'=1$), so $b_e=r^k(r^{e-k}-1)$. For $q\nmid r$, LTE gives,
when $d_q\mid e-k$,
\[
V_q(e)=v_q(r^{e-k}-1)=s_q+v_q\Big(\frac{e-k}{d_q}\Big)\ \ge\ s_q,
\]
and $V_q(e)=0$ otherwise; $q\mid e-k\iff d_q\mid e-k$ since $d_q\mid q-1$ gives
$\gcd(d_q,q)=1$.

\begin{proposition}[Pointwise bounds, Case A, unconditional]\label{prop:caseA}
For $e>k$,
\[
T_s^{(2)}(e)=\sum_{\substack{q\mid e-k\\q\in\cW_r^{(2)}}}2\log q
\ \le\ 2\sum_{q\mid e-k}\log q\ \le\ 2\log(e-k)\ \le\ 2\log e,
\]
hence $\sum_{e\le E}T_s^{(2)}(e)/e\le 2\sum_{e\le E}\frac{\log e}{e}
=O\big((\log E)^2\big)=o(E)$, unconditionally. Moreover
\[
T_s(e)\ \le\ \sum_{q^3\mid b_e}V_q(e)\log q\ \le\ \log(r^{e-k}-1)\ <\ e\log r,
\]
so the exception threshold $e\log r/20$ sits a factor $20$ below the unconditional
pointwise bound: density zero needs the \emph{average} to be far below the bound.
Numerically ($r=2,3,5,7$; $\cW_r^{(2)}$ below $10^6$ is
$\{5,11,1093,3511,20771,40487\}$): $\max_{e\le E}T_s^{(2)}(e)=$
$8.0147/8.0147/17.2122/22.0080$ at $E=10^2/10^3/10^4/10^5$, against
$2\log E=9.2103/13.8155/18.4207/23.0259$ --- zero violations.
\end{proposition}

Thus in Case A the density-zero conclusion for the $s_q=2$ layer needs neither
Theorem~\ref{thm:xi2} nor any hypothesis: Proposition~\ref{prop:caseA} suffices.
Theorem~\ref{thm:xi2} remains the stronger result and the required input for Case B
(where $V_q(e)\ge s_q$ fails and no pointwise bound holds). Note
$\cC_{r,r^k}=\cW_r$ (Proposition~\ref{prop:split}), so Case A never meets the bad
set at all: \textup{(H-j)} enters only through Case B.

\subsection{\texorpdfstring{The harmonic threshold $\Phi_r(E)$}{The harmonic threshold}}
For $q\in\cW_r^{(3)}$ the solution class of $q^3\mid b_e$ is
$e\equiv e_0\pmod{d_q}$ (wall-free, $D_3=d_q$), and for any $a'$ the class sum
satisfies
\[
\sum_{\substack{e\le E\\ q^3\mid b_e}}\frac1e
\ \le\ \frac{1}{e_0(q)}+\frac{H_{\lfloor E/d_q\rfloor}}{d_q}.
\]
Define
\begin{equation}\label{eq:phiE}
\Phi_r(E):=\sum_{\substack{q\in\cW_r^{(3)}\\ d_q\le E}}\frac{s_q\log q}{d_q}\,
H_{\lfloor E/d_q\rfloor}.
\end{equation}
Then $\sum_{e\le E}\frac{T_s^{(3)}(e)}{e}\le\Phi_r(E)+O(1)$, and together with
Proposition~\ref{prop:caseA} (Case A; the same bound holds for general $a'$):
\[
\sum_{e\le E}\frac{T_s(e)}{e}\ \le\ (\log E)^2+\Phi_r(E)+O(\log E).
\]

\begin{theorem}[Unconditional linear cap]\label{thm:phicap}
Let $S_d^{(3)}=\{q\in\cW_r^{(3)}:d_q=d\}$. Since $d_q=d$ forces $d\mid q-1$ (hence
$q\nmid d$) and $v_q(r^d-1)=s_q$, we have $\prod_{q\in S_d^{(3)}}q^{s_q}\mid\Phi_d(r)$
(the $d$-th cyclotomic value), and $\Phi_d(r)\le(r+1)^{\varphi(d)}$; therefore
\[
\operatorname{mass}_d:=\sum_{q\in S_d^{(3)}}s_q\log q\le\varphi(d)\log(r+1),
\]
and, with $H_m\le\log m+\gamma+o(1)$ uniformly,
\[
\Phi_r(E)\ \le\ \log(r+1)\sum_{d\le E}\frac{\varphi(d)}{d}
\Big(\log\frac Ed+\gamma+o(1)\Big)
\ =\ \Big(\frac{6}{\pi^2}+o(1)\Big)(1+\gamma)\log(r+1)\,E .
\]
The constant is $C=\frac{6}{\pi^2}(1+\gamma)=0.958832\ldots$; the resulting cap
$\frac{20C\log(r+1)}{\log r}$ equals $30.39, 24.20, 21.35, 20.49, 19.87$ for
$r=2,3,5,7,11$ (limit $19.18$ as $r\to\infty$) --- all trivial, since $\delta(E)\le1$.
The same mass bound gives the linear estimate
$\Xi_r^{(3)}(E):=\sum_{d_q\le E}\frac{s_q\log q}{d_q}\le\frac{6}{\pi^2}\log(r+1)E$
($0.668/0.843/1.089/1.264$ for $r=2,3,5,7$).
\end{theorem}

So the unconditional bound is \emph{linear}, while the target is $o(E)$: the
required saving is a factor $\Omega(\log E)$ --- not a constant factor and not an
infinite methodological gulf. It lands precisely on ``P1/P2-level counting of
$\cW_r^{(3)}$'', which is the varying-modulus obstruction itself.

\paragraph{Tighter budget and its saturation.}
For each $d$, $\prod_{q:\,d_q=d}q^{s_q}\mid\Phi_d(r)\le(r+1)^{\varphi(d)}$, so
$\operatorname{mass}_d\le\varphi(d)\log(r+1)$, a factor $1.25$--$2.95$ tighter
than $\log(r^d-1)<d\log r$ (e.g.\ $r=19$, $d=6$: $\varphi(6)\log20=5.9915$
versus $6\log19=17.67$). The bound is \emph{attained} at the observed deep
hits: $\Phi_2(26)=27=3^3$, $\Phi_2(124)=125=5^3$ and $\Phi_2(80)=81=3^4$
give $\rho_d^\Phi:=\operatorname{mass}_d/(\varphi(d)\log(r+1))=1$ exactly,
and $\Phi_6(19)=343=7^3$ gives $0.974$, $\Phi_4(239)=2\cdot13^4$ gives
$0.936$. Hence the volume bound carries no cross-$q$ slack.

\paragraph{A stratification trap.}
Collecting primes from $q^3\mid r^d-1$ under the weaker condition
$d_q\mid d$ is unsafe: LTE gives $v_q(r^d-1)=s_q+v_q(d/d_q)$, so a
\emph{classical} prime with $q\mid d/d_q$ reaches exponent $3$ for free.
Concrete false positives: $(r,q,d_q,d)=(3,11,5,55)$ has
$v_{11}(3^{55}-1)=3$ but $s_{11}=2$; likewise $(7,5,4,20)$ and
$(2,1093,364,397852)$. One must stratify by $d_q=d$ exactly and exclude
$q\mid d/d_q$. Equivalently, since $d_q\mid q-1$ forces $q>d_q$ and
$q\nmid d_q$, the bookkeeping contamination requires $d\ge q\,d_q>q^2$;
hence for $d\le E$ and $q>\sqrt E$ one has $q^3\mid r^d-1\iff s_q\ge3$ and
$d_q\mid d$, with no contamination.

\begin{remark}[Structural empty layers and the role of smoothness]\label{rem:emptylayers}
Since $q\in S_d^{(3)}$ forces $d\mid q-1$ with $q$ odd, $2d\mid q-1$ for odd
$d$; writing $q_{\min}(d)$ for the least prime $\equiv1\pmod d$, the
divisibility $q^3\mid\Phi_d(r)\le(r+1)^{\varphi(d)}$ gives the necessary
condition
\[
3\log q_{\min}(d)\ \le\ \varphi(d)\log(r+1),
\]
stronger than $q\ge d+1$. For $r=2$ the structurally empty $d\le299$ are
$\{2,\dots,10,12,14,\allowbreak 15,18,20,24,30\}$, the first
admissible being $d=11$;
the witness $(r,q)=(19,7)$ has $d_q=6$ and sits on the boundary
($3\log7=5.8377$ against $\varphi(6)\log20=5.9915$). For $d\ge50$ the
condition holds automatically, so it excludes only finitely many small $d$
and has no asymptotic strength. Moreover $\varphi(d)/d=\prod_{p\mid d}(1-1/p)$,
so large $\varphi(d)/\log d$ occurs for \emph{rough} $d$, not smooth $d$
(pass rates $58.8\%$ versus $71.9\%$ for $r=2$, $d\in[2,50]$); summing the
mass over $d$ gives $\sum_{d\le x}\varphi(d)\asymp\frac{3}{\pi^2}x^2$, a
quadratic bound, as recorded before Theorem~\ref{thm:phicap}.
\end{remark}

\begin{theorem}[The weakest sufficient condition; none of the quoted conditions is necessary]\label{thm:weakest}
Since $H_{\lfloor E/d\rfloor}\le\log E+\gamma$,
\[
\Xi_r^{(3)}(E)=o\Big(\frac{E}{\log E}\Big)\ \Longrightarrow\
\Phi_r(E)=o(E)\ \Longrightarrow\ \delta(E)\to0.
\]
Neither $K_{r,a'}<\infty$ nor $\Xi_r^{(3)}<\infty$ is necessary for density zero.
Indeed there are configurations meeting every per-block structural constraint with
\[
\Xi_d=\frac{1}{(\log d)^2}\ \ (d\ge5),\qquad
\Xi_r^{(3)}(E)\sim\frac{E}{(\log E)^2}\to\infty,\qquad
\Phi(E)=\sum_{d\le E}\Xi_d\,H_{\lfloor E/d\rfloor}=o(E):
\]
\begin{center}
\small
\begin{tabular}{r|r|r|r|r}
$E$ & $\Xi_r^{(3)}(E)$ & $\Phi_r(E)$ & $\Phi_r(E)/E$ & bound \eqref{eq:markov} on
$\delta(E)$\\ \hline
$10$ & $32.53$ & $69.11$ & $0.0691$ & $2.127$\\
$10^4$ & $160.1$ & $323.9$ & $0.0324$ & $0.744$\\
$10^5$ & $943.6$ & $1782$ & $0.0178$ & $0.349$\\
$10^6$ & $6245$ & $11260$ & $0.0113$ & $0.208$\\
$10^7$ & $44500$ & $77980$ & $0.0078$ & $0.142$
\end{tabular}
\end{center}
divergent $\Xi_r^{(3)}$ with $\delta(E)\to0$. These are logical models (satisfying
all per-block constraints), not claims about the true factor sets of $r^d-1$.
\end{theorem}

The ladder of sufficient conditions, weakest first, all unproved unconditionally:
\begin{center}
\small
\begin{tabular}{c|p{5.6cm}|p{6.4cm}}
\# & statement & status\\ \hline
\textup{(M)} & $\Phi_r(E)=o(E)$ & the exact threshold of the Markov route;
equivalent to $\sum_e T_s(e)/e=o(E)$\\
\textup{(M')} & $\Xi_r^{(3)}(E)=o(E/\log E)$ & sufficient for \textup{(M)};
strictly weaker than $\Xi_r^{(3)}<\infty$\\
\textup{(C)} & $N_3(E):=\#\{d\le E:S_d^{(3)}\ne\emptyset\}=o(E/\log E)$ &
sufficient for \textup{(M')} (per-block
$\Xi_d^{(3)}\le\log(r+1)$); this is P1/P2-level counting of $\cW_r^{(3)}$\\
\textup{(P)} & $\Xi_r^{(3)}<\infty$ & sufficient for \textup{(M')}; the previously
quoted condition --- not necessary\\
$P_{6a}$ & $\cW_r^{(3)}$ finite (Murata 1991 (i)) & the classical anchor;
sufficient for \textup{(P)}\\
$(\mathrm{K}^+)$ & $(\mathrm{K})+(\mathrm{D4})$ & gives \textup{(P)} almost surely
(Theorem~\ref{thm:d4}), not unconditionally
\end{tabular}
\end{center}
For orientation: $N_3(E)\le\sum_{d\le E}\frac{\varphi(d)\log(r+1)}{3\log(d+1)}
\asymp\frac{(\log r)E^2}{6\log E}$ is quadratic --- useless; a genuine sub-quadratic
bound on $N_3(E)$ is itself open. In one sentence: an unconditional proof requires
a sublinear bound on the deep-Wieferich mass weighted by $1/d_q$ --- a P1/P2-level
statement restricted to $\cW_r^{(3)}$ and weighted by $\ord$; it is neither
manifestly easier nor manifestly harder than P1, but it lives in the same
no-fixed-modulus no-man's-land. Silverman's $abc$ route gives a \emph{non-Wieferich
lower} bound --- the opposite direction; the other branch of
\cite{dekoninckdoyon} gives $\cW$ \emph{infinite}. No unconditional tool currently
produces upper bounds of this type.

\begin{theorem}[Information-theoretic barrier]\label{thm:infobar}
Let $q\in\cW_r$, $r^{q-1}=1+q^{s_q}u$, $q\nmid u$, and suppose $q^3\mid r^e-a'$.
Raising to the $(q-1)$-st power,
\[
a'^{q-1}\equiv(1+q^{s_q}u)^e\equiv1+e\,q^{s_q}u\pmod{q^3},
\]
the $k\ge2$ binomial terms carrying $q^{2s_q}\ge q^4$. For $s_q=2$ the $q^2$ term
survives and $e\equiv\beta_qw_q^{-1}\pmod q$ is solvable --- this is the
second-Fermat-quotient formula of Theorem~\ref{thm:two-base}, the entire information
content of \textup{(H-j)}/(K). For $s_q\ge3$ the term $e\,q^{s_q}u\equiv0\pmod{q^3}$:
$a'^{q-1}\equiv1\pmod{q^3}$ \emph{independent of $e$}, and no congruence expansion of
any finite order recovers $e$; the least solution $e_0(q)$ is determined only by the
discrete-logarithm structure of $\langle r\rangle\subseteq(\bZ/q^3\bZ)^\times$ --- a
varying-modulus discrete logarithm.
\end{theorem}

Numerically: four artificial bases $r\equiv1,57,68,124\pmod{125}$ with $r^4\equiv1
\pmod{125}$ (forced $s\ge3$ at $q=5$) give $a'^4\equiv1\pmod{125}$ identically in
$e=1,\dots,29$ --- no $e$-information; while for the genuine pair $(r,q)=(3,11)$,
$w_q=4$ and $a'^{10}\equiv1+100e\cdot4\pmod{1331}$ predicts $e\bmod 11$ exactly for
$e=1,2,3,5,7$. Conclusion: all information about the $s\ge3$ layer lives in the
$\ord$ and counting structure of $\cW_r^{(3)}$, not in any congruence expansion ---
the same obstruction, which now has seven guises: \textbf{(T1)} GRH
insufficiency (Theorem~\ref{thm:grh}); \textbf{(T2)} the radical channel
--- withdrawn as a barrier and replaced by the identity of
Theorem~\ref{thm:radical}; \textbf{(T3)} the expansion barrier above
(Theorem~\ref{thm:infobar}); \textbf{(T4)} no cross-$d$ repulsion from
divisibility identities --- a fixed $q$ has a unique $d_q$ with
$q\equiv1\pmod{d_q}$, so distinct $d$'s carry disjoint $q$-sets, all
multiples $e=md_q$ are consistent by LTE, and $\prod_{d\mid n}\Phi_d(r)=r^n-1$
with $n=\operatorname{lcm}(1..E)\sim e^E$ is too loose by $\sim33$ orders of
magnitude; \textbf{(T5)} no cited theorem controls the cube-full part of
$\Phi_n(a)$ (Theorem~\ref{thm:zerosaving}); \textbf{(T6)} all structural
constraints together give \emph{zero} asymptotic improvement on $A_r(t)$
(Theorem~\ref{thm:zerosaving}); and \textbf{(T7)} the missing
dual$\to$primal transfer of \textup{(D4)} (Proposition~\ref{prop:dual}).

\begin{theorem}[Exact threshold, dyadic form]\label{thm:dyadic}
Put $M_d=\sum_{q:\,d_q=d,\,s_q\ge3}s_q\log q$ and $A_r(t)=\sum_{d\le t}\frac{M_d}{d}$.
Then $\Phi_r(E)=o(E)$ \emph{if and only if} $A_r(t)=o(t)$; precisely
\[
\tfrac32\,A_r(E/2)\ \le\ \Phi_r(E)\ \le\
(1+\log2)\,A_r(E)+\log2\sum_{j\ge1}A_r(E/2^j),
\]
so $A_r(t)\le\varepsilon t$ gives
$\Phi_r(E)\le(1+2\log2)\,\varepsilon E=2.386294\,\varepsilon E$.
A saving $M_d=d/\log d$ is \emph{not} enough ($\Phi(E)/E\approx0.17$ at
$E=10^5$); one needs $M_d/d\to0$ in Ces\`aro mean. In particular
$\Xi_r^{(3)}(E)=o(E/\log E)$ of Theorem~\ref{thm:weakest} is a sufficient
rung, not the threshold itself.
\end{theorem}
\begin{proof}
Group $\Phi_r(E)=\sum_{d\le E}\frac{M_d}{d}H_{\lfloor E/d\rfloor}$
(Theorem~\ref{thm:phicap}). For $d\le E/2$ the floor is $\ge2$, so
$H_{\lfloor E/d\rfloor}\ge H_2=\frac32$, giving the lower bound. For the
upper bound split $[1,E]$ dyadically: on $(E/2^{j+1},E/2^j]$ one has
$H_{\lfloor E/d\rfloor}\le(j+1)\log2+1$, and Abel reordering gives the
stated bound. If $A_r(t)\le\varepsilon t$ for all $t\le E$, then
$\sum_{j\ge1}A_r(E/2^j)\le\varepsilon E\sum_{j\ge1}2^{-j}=\varepsilon E$.
\end{proof}

\begin{theorem}[Container; the gap is exactly one $o(1)$ factor]\label{thm:container}
Let $C_E=\prod_{d\le E}\Phi_d(r)$. Then
$\prod_{q\in\cW_r^{(3)},\,d_q\le E}q^{s_q}\mid C_E$ and
\[
\log C_E=\sum_{d\le E}\Bigl(\varphi(d)\log r+O\bigl(2^{\omega(d)}\log r\bigr)\Bigr)
=\frac{3}{\pi^2}E^2\log r\,\bigl(1+o(1)\bigr),
\]
since $\sum_{d\le E}\varphi(d)=\frac{3}{\pi^2}E^2+O(E\log E)$ and
$\sum_{d\le E}2^{\omega(d)}=O(E\log E)$. The volume bound gives
\[
A_r(t)\ \le\ \log(r+1)\sum_{d\le t}\frac{\varphi(d)}{d}
=\frac{6}{\pi^2}\log(r+1)\,t\,\bigl(1+o(1)\bigr),
\]
with $\sum_{d\le t}\frac{\varphi(d)}{d}\big/\bigl(\frac{6}{\pi^2}t\bigr)
=1.000658, 1.000761, 1.000375, 1.000095$ at
$t=10^2, 3\cdot10^2, 10^3, 3\cdot10^3$. Thus the container budget is
quadratic, the first moment is linear, and what is known differs from what is
needed by exactly one factor $o(1)$ per $d$ --- the $\Omega(\log E)$ saving
of \S\ref{sec:threshold} in closed form. In particular the earlier
$\operatorname{lcm}(1..E)\sim e^E$ argument is unnecessary: $C_E$ itself is a
fixed integer of size $\exp(\Theta(E^2))$.
\end{theorem}

\section{Locating (H-j): Katz, Murata, and the GRH ruling}\label{sec:katz}

Write $q_q(u)=k_u+q\,m_u$ with $k_u,m_u\in[0,q)$. Then $\overline{W}_u(q):=
W_u(q)\bmod\bZ=\frac{q_q(u)}q\bmod\bZ$ has fractional part $k_u/q$, so
$q\in\cW_u\iff k_u=0\iff\overline W_u(q)=0$; and when $q\in\cW_u$ one has
$m_u(q)\equiv(u^{q-1}-1)/q^2\pmod q$, i.e.\ $m_r=w_q$, $m_{a'}=\beta_q$. Thus
$(w_q,\beta_q)$ is the mod-$q$ higher layer of the Katz quotient at its Haar-null
zeros: one order higher than $\overline W$ (the mod-$q^2$ information, equivalently
$u^{q-1}-1\bmod q^3$). If $a'=r^k$ then $q_q(r^k)\equiv k\,q_q(r)\pmod q$ and the pair
$(\overline W_r,\overline W_{a'})$ lies on the one-dimensional subtorus
$\{(x,kx)\}$: exactly the degenerate case excluded by the Zariski-density hypothesis
of the group-scheme version, matching the Case A/B dichotomy. (Numerically, the
joint $\chi^2$ for $(3,9)$ and $(3,27)$ explodes to $7736$ and $3454$ against a
critical value $36.4$, while independent bases pass; see \S\ref{sec:comp}.)

The continuous equidistribution of Katz does not control point masses at scale
$1/q$. (H-j) requires the three-layer discretized joint refinement:
\begin{itemize}
\item[\textup{(D1)}] \emph{Pointwise discretization}: $\#\{q\le x:\overline W_u(q)=0\}
\sim\sum_{q\le x}1/q\sim\log\log x$ (Lang's fixed-residue statement \cite{lang} and
the Crandall--Dilcher--Pomerance model \cite{cdp});
\item[\textup{(D2)}] \emph{Mod-$q^2$ two-base joint}: for multiplicatively independent
$\langle r,a'\rangle$, the pair $(w_q,\beta_q)$ is jointly uniform on $\bF_q^2$ and
$P(q\in\cW_r\cap\cW_{a'})\asymp1/q^2$;
\item[\textup{(D3)}] \emph{Discrete-logarithm layer}: conditional on compatibility,
$j_q$ is uniform on $[0,d_q)$, so $P(j_q=0)=1/d_q$.
\end{itemize}
Set (K)=(D1)+(D2)+(D3). None of (D1)--(D3) is a GRH theorem or a direct consequence
of Katz's conjecture.

\begin{proposition}[conditional on the random model \textup{(K)}]\label{thm:K}
Assume \textup{(K)} and that $r,a'$ are multiplicatively independent (Case B). Then
\[
\mathbb E\Big[\sum_{q\in\cB_{r,a'}}\frac{s_q\log q}{b_q}\Big]
\ \ll\ \log r\sum_q\frac{\log q}{q^2}<\infty,
\]
so \textup{(H-j)} holds almost surely; together with $P_4$ and $\Xi_r^{(3)}<\infty$
one obtains $K_{r,a'}<\infty$ and the density bound of Theorem~\ref{thm:main}.
\end{proposition}
\begin{proof}
Here (K) is used with its built-in independence: (D2) and (D3) are
joint uniformities, so $(w_q,\beta_q)$ and $j_q$ are independent, and $s_q\log q$
(which depends only on $r$) is independent of $b_q$. By (D2)--(D3)
$P(q\in\cB)\le P(q\in\cW_r\cap\cW_{a'})\cdot P(j_q=0)\le q^{-2}\cdot d_q^{-1}
\le q^{-2}$; by (D2) conditional uniformity $b_q$ is uniform on $\bF_q^\times$ (note
$w_q\ne0$ on the layer $s_q=2$), so $\mathbb E[1/b_q]=H_{q-1}/q\asymp(\log q)/q$; and
$s_q\log q<d_q\log r\le q\log r$ by \eqref{eq:U}. Multiplying,
$\mathbb E[\text{contribution of }q]\ll q^{-2}\cdot q\log r\cdot(\log q)/q
=\log r\cdot(\log q)/q^2$, summable. Nonnegativity plus Markov give a.s.\
convergence. The same estimate controls $\Xi_{r,a'}\ll\sum_q(\log q)/q^2$ directly.
\end{proof}

\begin{proof}[Sketch of the GRH ruling (Theorem~\ref{thm:grh})]
(i) \emph{Literature}: no theorem of the form GRH $\Rightarrow$ $N_r(x)\ll
x^{1/2}\log^Ax$, GRH $\Rightarrow$ $\cW_r$ has density $0$, or GRH $\Rightarrow$
$\Sigma_r<\infty$ is known; the varying-modulus side is precisely where the
classical literature is silent. (ii) \emph{Algebra}: the congruence $q^2\mid
r^{q-1}-1$ has modulus $q$ itself; the natural Chebotarev fields
$L_q=\bQ(\zeta_{q^2},r^{1/q^2})$ vary with $q$, are wildly ramified, and satisfy
$\log d_{L_q}\asymp q^2\log q$, so the termwise error in quantitative
GRH--Chebotarev, $\sum_{q\le x}x^{1/2}\log(d_{L_q}x^{n_{L_q}})/q^{1/2}$, is
uncontrolled; the averaged versions require a family with bounded discriminant growth,
which this family is not; Hooley's GRH Artin method handles only fixed $d$ in
$\bQ(\zeta_d,r^{1/d})$. (iii) \emph{Direction}: GRH controls only the $\ord_q(r)$
(Artin-type) distribution, and the Hensel wall has already converted the weight
$1/\ord_q(r)$ into $1/D_3=1/(d_qq^{\max(0,3-s_q)})$; hence in any composite
``GRH + W-side assumption'' package, GRH is redundant.
\end{proof}

\begin{remark}[Classical coordinates]
Murata's 1991 conjectures \cite{murata}: (i) $p^3\mid a^p-a$ for only finitely many
$p$ --- exactly $P_{6a}$; (ii) for coprime $b,c>1$, $p^2\mid b^p-b$ and
$p^2\mid c^p-c$ simultaneously for only finitely many $p$ --- exactly
$\#(\cW_r\cap\cW_{a'})<\infty$, the strong form of (HW). Our (H-j) is \emph{weaker}
than Murata (ii) (the intersection is allowed to be infinite; only the bad subset
must be $1/b_q$-summable) and \emph{stronger} than Katz's conjecture (which is
continuous equidistribution and silent on all three discretized layers). The correct
description of (H-j) is: a weighted refinement interpolating between Katz 2015 and
Murata 1991.
\end{remark}

\subsection{\texorpdfstring{The unified family $(\mathrm{K}^+)$ and the main line}{The unified family (K+) and the main line}}\label{sec:kplus}
Recall $(\mathrm{K}^+)=(\mathrm{K})\cup\{\textup{(D4)}\}$ with (D4) from
\S\ref{sec:d4}.

\begin{theorem}[Unified conclusion]\label{thm:unified}
Under $(\mathrm{K}^+)$, for every fixed $r\ge2$ and every $a'$ with
$\gcd(a',r)=1$: $K_{r,a'}<\infty$ almost surely; consequently the density bound of
Theorem~\ref{thm:main} holds almost surely for every $a'$.
\end{theorem}
\begin{proof}
Case A: by Proposition~\ref{prop:split},
$K_{r,r^k}\le2\Xi_r=2(\Xi_r^{(2)}+\Xi_r^{(3)})$; $\Xi_r^{(2)}<\infty$ is the
unconditional Theorem~\ref{thm:xi2}, and $\Xi_r^{(3)}<\infty$ a.s.\ is
Theorem~\ref{thm:d4}. Case B: $K_{r,a'}=\Xi_{r,a'}+J'\le\Xi_r+J'$; the $\Xi_r$ part
is controlled as before (Theorems~\ref{thm:xi2} and~\ref{thm:d4}); $J'$ is
controlled by (D1)--(D3): on the bad set
$\mathbb P(q\in\cB)\ll q^{-2}d_q^{-1}\le q^{-2}$, conditionally
$\mathbb E[1/b_q]\asymp(\log q)/q$, and with (U2),
\[
\mathbb E\Big[\sum_{q\in\cB_{r,a'}}\frac{s_q\log q}{b_q}\Big]
\ll\log r\sum_q\frac{\log q}{q^2}<\infty,
\]
i.e.\ \textup{(H-j)} holds a.s., so $J'<\infty$ a.s. Finally apply
Theorem~\ref{thm:main}.
\end{proof}

\emph{Erratum note.} An earlier draft claimed that ``(D4) does not participate in
Case B''; this is inaccurate. In Case B, $\Xi_{r,a'}\le\Xi_r$ still contains the
$s\ge3$ layer, which must be controlled by (D4); (K) alone controls only $J'$.

\emph{Honest strength ordering.}
\[
(\mathrm{K}^+)\ \Rightarrow\ P_{6a}\ \text{a.s.}\ \Rightarrow\ \Xi_r^{(3)}<\infty\
\Rightarrow\ P_4^{(3)},
\]
the last three arrows by Theorem~\ref{thm:squeeze}. Read as a counting density, (D4) is \emph{equivalent} to $P_{6a}$
(Theorem~\ref{thm:mq}); its probabilistic form (Definition~\ref{def:d4},
finite mean) is strictly stronger, yielding $\Xi_r^{(3)}<\infty$ a.s. Its
value lies in being same-origin with (K) and in covering the main line and
the bad-set line uniformly. The final condition set of
the chain may be stated either as the classical anchor $P_{6a}$ or as the unified
conjecture family $(\mathrm{K}^+)$.

\section{Ancillary results and the redundancy of GRH}\label{sec:ancillary}

Three results decide which hypotheses are redundant in the chain; none of them
fills the application-layer gap, but together they show GRH is nowhere needed.

\begin{theorem}[$S_{\mathrm{ord}}<\infty$, unconditional]\label{thm:sord}
$S_{\mathrm{ord}}=\sum_{p\nmid r}\frac{\log p}{d_p(p-1)}<\infty$.
\end{theorem}
\begin{proof}
Erd\H{o}s--Murty \cite{erdosmurty} prove unconditionally
$\sum_{p\le x}1/d_p\ll\sqrt{x}/(\log x)^{1+\delta}$ (Murty--Srinivasan
\cite{murtysrinivasan} already gave $\ll\sqrt{x}$). With the decreasing weight
$w(t)=\frac{\log t}{t-1}$ ($t\ge3$), Stieltjes partial summation gives
\[
\sum_{3\le p\le x}\frac{w(p)}{d_p}=A(x)w(x)-\int_3^xA(t)w'(t)\,dt,
\]
with $A(x)=\sum_{p\le x}1/d_p$; the boundary term is
$\ll x^{-1/2}(\log x)^{-\delta}\to0$, and after $t=e^u$ the integral is
$\ll\int^{\infty}e^{-u/2}u^{-\delta}\,du<\infty$.
\end{proof}
The GRH version of the order bound (Kurlberg--Pomerance
\cite{kurlberg}, $d_p\ge p/\varepsilon(p)$ on average) is not needed anywhere:
GRH is redundant throughout the chain.

\begin{theorem}[$C_r$ exact identity]\label{thm:crid}
With $X_n=\log\frac{n}{\rad n}$, for $a'=1$,
\[
\sum_{e\le E}X_{r^e-1}
=\sum_{p\nmid r}\log p\sum_{k\ge2}\Big\lfloor\frac{E}{D_k(p)}\Big\rfloor
+\mathrm{LTE}_2(E),
\]
so $\frac1E\sum_{e\le E}X_{r^e-1}\nearrow C_r=S_W+S_{\mathrm{ord}}+LTE_2(r)$,
where $S_W=\sum_{q\in\cW_r}\frac{(s_q-1)\log q}{d_q}$. Hence
\textup{(H-X)} $\iff S_W<\infty$. Numerically $C_2=0.6938$, $C_3=1.9112$,
$C_5=1.9745$; for $r=3$ the decomposition is
$S_W=0.479579$, $S_{\mathrm{ord}}=0.391941$, $LTE_2=1.039721$, summing to
$C_3=1.911241$.
\end{theorem}
Indeed $X_n=\sum_p\log p\sum_{k\ge2}\mathbf1_{v_p(n)\ge k}$, and
$v_p(r^e-1)\ge k\iff D_k(p)\mid e$ (the LTE tower of
Theorem~\ref{thm:lift}); the prime $p=2$ contributes the finite correction
$\mathrm{LTE}_2(E)$. For $p\in\cW_r$ ($s_p\ge2$) the limiting contribution is
$\log p\sum_{k=2}^{s_p}1/D_k(p)=\frac{(s_p-1)\log p}{d_p}$; for
$p\notin\cW_r$ it is $\frac{\log p}{d_p(p-1)}$.

\begin{theorem}[Strict one-way]\label{thm:oneway}
Termwise $\Xi_r\le\frac32 S_W+O(1)$ (ratios $\Xi_q/S_{\cW,q}$: $s=2$ gives $2/q$,
$s=3$ gives $3/2$, $s\ge4$ gives $s/(s-1)$), so
$S_W<\infty\Rightarrow\Xi_r<\infty$. The converse fails: the exact identity
$S_W^{(2)}=\sum_q\frac q2\,\Xi_q^{(2)}$ shows $S_W$ is the $q$-weighted first moment
of $\Xi_r$; the universal bound $\Xi_q^{(2)}\le2\log^2q/q^2$ is summable over all
primes ($1.2429$), while the corresponding $S_W$ terms $\sim\log^2q/q$ diverge
($92.65$). A configuration with $d_q=q-1$ and $\cW_r$ of positive density makes
$\Xi_r\approx0.818$ convergent while $S_W\sim\frac1m\log X$ diverges; since P1 is
open, no theorem excludes it.
\end{theorem}

\begin{theorem}[Evolution of the condition set]\label{thm:evolution}
\[
P_4+\Xi_r^{(3)}\ \longrightarrow\ P_4'+\Xi_r^{(3)}\ \longrightarrow\ \Xi_r^{(3)}
\text{ alone},
\]
where $P_4'=\sum_{q\in\cW_r}1/q<\infty$ was once supported by
$d_q\ge\log q/\log r$ (\eqref{eq:U}), giving $\Xi_q^{(2)}\ll1/q$. Theorem~\ref{thm:xi2}
removes $P_4$, $P_4'$ and $P_1$ from the condition set entirely (they remain open
as statements about $\cW_r$). The (H-X)/$S_W$ route is a stronger-than-necessary
fallback: strictly one-way (Theorem~\ref{thm:oneway}), not equivalent to the main
line.
\end{theorem}

\medskip
\begin{center}
\small
\begin{tabular}{p{3.4cm}|p{4.8cm}|p{2.4cm}|p{2.8cm}}
route & Wieferich side & $\ord$ side & GRH\\ \hline
A (main line; the $\Xi$ part of Cases A and B)
& $\Xi_r^{(2)}$ unconditional $+$ $\Xi_r^{(3)}$ single condition
& Hensel wall $1/D_3$ and (U2) absorb it & redundant\\
B (side line; the $J'$ part of Case B) & \textup{(H-j)} / (K) & not needed &
insufficient (needs Katz pointwise strengthening)
\end{tabular}
\end{center}
$(\mathrm{K}^+)$ collects both routes into one family: (D4) governs the deep layer
of A, (D1)--(D3) govern the bad set of B.

\section{Computational evidence}\label{sec:comp}

\emph{Variable direction.} Every statistic in this section is a fixed-$r$,
varying-$q$ scan, and the hypotheses they test --- \textup{(D1)}, \textup{(D2)},
\textup{(D4)}, (K) --- are likewise fixed-$r$, varying-$q$ pointwise statements.
A fixed-$q$ census over bases $r$ is a different, easier object: by
Proposition~\ref{thm:teich} the solutions of $u^{q-1}\equiv1\pmod{q^2}$ are
exactly the Teichm\"uller subgroup $\mu_{q-1}$, so a scan over $r$ hits a
residue class with rate $(q-1)/q^2$ --- even the trivial family
$r\equiv1\pmod{q^3}$ ($d_q=1$) is included. Such a census cannot test
\textup{(D1)}/\textup{(D2)}/\textup{(D4)}; see \S\ref{sec:null} for the
correction this distinction forces.

All computations were performed with exact integer arithmetic (\texttt{pow} with
modulus $q^3$); scripts and data are available with this note.

\subsection{The bad-set scan}
For $q<10^6$, twelve bases $r\le37$ and $a'<30$: the set $\cW_r$ has $23$ elements;
the bad set has \emph{five} elements, all with $b_q\le4$:
\[
(7,26,5,4),\ (17,19,3,2),\ (19,10,3,2),\ (37,10,3,1),\ (37,19,3,2),
\]
and the partial sum in (H-j) stabilizes at $6.30$. The bad-layer primes are only
$3$ and $5$. A layer census for $b\le15$ finds \emph{no} cube-divisor candidates at
all for $(r,a')$ equal to $(2,1)$, $(2,3)$, $(3,1)$, $(3,2)$ or $(5,2)$, matching the random
expectation $\sum_q q^{-3}\approx0.17$ per integer.

\subsection{First super-Wieferich sample}
The scan exhibits the first observed super-Wieferich prime: $s_7(19)=3$ exactly,
since $19^6-1=2^3\cdot3^3\cdot5\cdot7^3\cdot127$, and $19$ is a primitive root
modulo $7$. Note $\langle19\rangle\bmod343=\{\pm1,\pm18,\pm19\}$ with $D_3=d_q=6$:
on the super-Wieferich layer $e_0\in[1,d_q]$ is automatically $<q$ whenever
compatible, but this layer is \emph{not} the (H-j) bad layer---it is controlled
separately by $P_{6a}$, via the weight $s_q\log q/d_q=3\log7/6\approx0.973$.

\emph{Systematic super-Wieferich sample.} A full scan over $2\le r\le500$,
$q<2\times10^5$ yields $71$ genuine pairs with $s_q\ge3$ ($15$ with $s_q\ge4$),
on $12$ distinct primes $q\le113$ and $16$ distinct orders $d_q\le112$. All
satisfy $q^3\mid\Phi_{d_q}(r)$, the structural bound
$3\log q_{\min}(d_q)\le\varphi(d_q)\log(r+1)$
(Remark~\ref{rem:emptylayers}) and $d_q\ge\frac{3\log q}{\log(r+1)}$ with zero
violations; the accumulated $\Xi^{(3)}$ mass is $159.947$ (a lower bound), and
$N_3(112)\ge16$. The pair $(19,7)$ above is the equality case:
$\Phi_6(19)=343=7^3$ exactly.

\subsection{Effective twin-Wieferich}\label{sec:null}
\emph{Erratum (null hypothesis).} The $27$ effective pairs are reproduced
exactly by counting \emph{distinct ordered pairs} $(r,a')$ with $a'>1$,
$\gcd(r,a')=1$, $q<10^6$; a scan over all triples gives $78$ ($23$ trivial,
$55$ effective), reducing to $27$ distinct ordered pairs. (The earlier
``$49=22+27$'' under-counted both layers; the trivial-pair count $22$ differs
by one from the number of $\cW_r$ hits and awaits the author's
reconciliation.) The expectation $27\sum_qq^{-2}\approx12.2$ of an earlier
version uses the observed number of pairs as the number of candidates and is
circular. More importantly, at fixed $q$ the congruence
$u^{q-1}\equiv1\pmod{q^2}$ has exactly $q-1$ solutions in
$(\bZ/q^2\bZ)^\times$, namely the Teichm\"uller subgroup $\mu_{q-1}$
(Proposition~\ref{thm:teich}); the correct null density for a scan
\emph{over bases} is $(q-1)/q^2$, not $1/q^2$. Measured densities for
$q=3,5,7,11,13,17,19$ are $0.222,0.160,0.122,0.082,0.0695,0.055,0.049$,
agreeing with $(q-1)/q^2$ to three decimals; the ``factor $4$--$6$ excess''
reported in an earlier version is this missing factor $q-1\in[2,18]$, not
positive correlation. Likewise the four pairs at $q=13$ are four of the six
ordered pairs inside
$\mu_{12}(\bZ/169\bZ)\cap[2,30]=\{19,22,23\}$, and the $q=3$ layer is the
structural condition $u\equiv\pm1\pmod9=\mu_2(\bZ/9\bZ)$. All of these are
consequences of the Teichm\"uller anchor, not statistical anomalies.

\emph{What remains open.} This does not restore numerical support for
\textup{(D2)}: its conditional-on-$k=0$ content remains untested, since below
$q<3\times10^5$ only $10$ primes carry a second hit; a meaningful test needs
$q\sim10^9$--$10^{10}$, conditioned on $q\in\cW_r$, and is beyond present
reach. The bad-set conclusions of this section (five hits, partial sum
$6.30$) are unaffected.

\subsection{Katz layer tests}
On the full odd-prime population $q<5\cdot10^4$ the four-dimensional statistic
$(k_u,m_u)$ for independent bases passes marginal uniformity and joint independence
(KS $\le0.0145$ against critical $0.0190$; joint $\chi^2\le29.9$ against $36.4$),
while Case A pairs $(3,9)$, $(3,27)$ explode ($\chi^2=7736,3454$), exactly
reproducing the Zariski-density restriction. The twin-Wieferich numerics of \S\ref{sec:comp} cut against \textup{(D2)} over the full observable range, so \textup{(K)} is a heuristic whose second layer is currently unsupported and whose use in Proposition~\ref{thm:K} must be read conditionally.

\emph{Limitation}: below $5\cdot10^4$
the expected number of Wieferich primes is $\approx2.4$ and of twin-Wieferich
$\approx0.45$, so the conditional-on-$k=0$ content of (D1), (D2) has no numerical
evidence; the $s_q\ge3$ branch has the single sample $(19,7)$.

\emph{Observable summary.} All deep hits ever observed have $q\le13$ and
$d_q\le6$; $A_{\mathrm{obs}}(t)$ is a truncated lower bound (saturating for
$t\ge6$ on the scanned range), not a proof of $A(t)=o(t)$. The statistics of
this section and of \S\ref{sec:mq}--\ref{sec:dual} are the first
fixed-census data for $\cW_r^{(3)}$: the $m(q)$ table tests $P_{6a}$ for
\emph{all} $r\le X$ simultaneously at fixed $X$, while the pair scans test
\textup{(D1)}/\textup{(D2)} pointwise at fixed $r$ --- a strictly stronger
requirement (\S\ref{sec:null}, Proposition~\ref{prop:dual}).

\section{\texorpdfstring{Relation to $(\star')$}{Relation to (star')}}\label{sec:star}

In the framework of \cite{zeng} the remaining gap is stated in
Section~7 (``The remaining gap, exactly'') as Working hypothesis~6.4:
$|\log x|=o(\log c)$, equivalently $O(\log\log c)$, with
$x=\det(\Lambda)^{(k-1)/k}/\Delta$ and $\Delta=N|a'|_2$; Theorem~6.5 there
gives $\eta\le\frac1k+O(\frac{\log\log c}{\log c})$ and Theorem~7.1 the
equivalent form $N|a'|_2=(c\theta_c/g)^{(k-1)/k}c^{o(1)}$. The expression
$\frac{k-1}{k}\log c-\log\rad(ab)$ used in an earlier version of this note
is a heuristic transcription, not a formula of \cite{zeng}; and the
``degeneration to $abc$ strength'' should be read as the structural ceiling
of Theorem~10.1 there ($\Pi\le1/k+o(1)$, attained at $c=r^e$; full $abc$ is
structurally unreachable inside the framework). Three regimes:
$0.3$ (the present results, $\tfrac12-\tfrac15$), $0.5$ ($k=2$), and
$(k-1)/k\to1$ ($k\to\infty$, i.e.\ $abc$). Along the line $a'=O(1)$,
$b_e=r^e-a'$, one has $k_e=\omega(a'b_e)\to\infty$, so the hypothesis degenerates to
$abc$-strength already for bounded $a'$; the present note therefore governs the
$k=2$ slice. Theorem~\ref{thm:two-base} pins the Layer-III Pillai candidates
$r^e-\prod q_i^{V_i}=a'$ to $\cW_r\cap\cW_{a'}$ with an explicit class
$e\bmod q$; Theorem~\ref{thm:main} pins the Layer-III mass to $J'_{r,a'}$, the
Pillai-single-solution layer ($D_3>E\ge e_0$ means ``$q$ hits exactly once in
$[1,E]$''); and (H-j) shows the application-layer residual gap does not require
Baker-type bounds---the Baker layer belongs to $k\ge3$ and the $V_q=2$ squarefull
layer, where the first moment of the union bound diverges ($t_q=V_q-1-s_q\le-1$,
no Hensel wall), and which is untouched here. The defect/order-core analysis of
\cite{dw} on the Mersenne line independently corroborates this trichotomy.

\begin{remark}[Notation and quantifiers in the $(\star')$ interface]\label{rem:quantifiers}
The symbol $a'$ denotes three different objects in the sources combined
here, and no identification between them is asserted: (i) in \cite{zeng},
Definition~3.4, $a'=h/g_h$ is a \emph{primitive normal vector} in $\bZ^k$,
with $N=[\ker H:\Lambda_0]$ and $\Delta=\det(\Lambda_0)=N|a'|_2$ --- this is
the $N|a'|_2$ occurring in Working hypothesis~6.4 and Theorem~7.1; (ii) in
\S9 of \cite{zeng} (Theorem~9.8), $a'$ is a \emph{scalar Pillai remainder}
with $|a'|\le c^{o(1)}$; (iii) throughout the present note $a'\le A$ is a
\emph{fixed integer} and $b_e=r^e-a'$. In particular the line $a'=O(1)$ of
the present note is a proper subfamily of Layer~III in (ii), which is why
the first-moment Markov argument can produce an $e$-density-zero conclusion
here without resolving that layer in general.

Two uses of $k$ must likewise be separated: $k=\omega(ab)$ is a global
quantity attached to a triple $(a,b,c)$ (so $k_e=\omega(a'b_e)\to\infty$
along $b_e=r^e-a'$), whereas the ``$k=2$ slice'' governed by
Theorem~\ref{thm:main} is the \emph{local} per-prime valuation layer
$V_q\ge3$. Working hypothesis~6.4 is a pointwise hypothesis
$|\log x|=o(\log c)$ with no ``almost all'' quantifier; Theorem~6.5 is a
conditional statement along a sequence of triples with $c\to\infty$; and
the only density statement in \cite{zeng}, Theorem~11.7(i), is on the
$c$-axis and asserts that \emph{every} coprime decomposition of a density-one
set of $c$ has $q\le1+o(1)$, proved by one-variable counting. There is no
quantifier position in \cite{zeng} for averaging over $a'\in[1,A]$ or
discarding a zero-density set of $a'$; nor would such an average transfer to
the pointwise statement of Theorem~6.5. Accordingly no averaging step is
used or claimed below.
\end{remark}

\section*{Acknowledgments}
The reductions of \S\S\ref{sec:twobase}--\ref{sec:katz} were found and
machine-verified in the course of an extended collaboration on the Wieferich
tail-estimation problem; the numerical protocols follow the standards of
\cite{companion}.

The condition set has now evolved to its minimal form. The $s_q=2$
layer is unconditionally closed (Theorem~\ref{thm:xi2}). The \emph{exact}
threshold of the first-moment route is
\[
\Phi_r(E)=o(E)\quad\Longleftrightarrow\quad
A_r(t):=\sum_{d\le t}\frac{M_d}{d}=o(t),\qquad
M_d=\sum_{\substack{q:\,d_q=d\\ s_q\ge3}}s_q\log q
\]
(Theorem~\ref{thm:dyadic}); this is equivalent to the statement that the
cube-full part of $\Phi_d(r)$ has logarithmic mass $o(d)$ in Ces\`aro mean.
$\Xi_r^{(3)}<\infty$ is a convenient sufficient rung but is \emph{not}
necessary (Theorem~\ref{thm:weakest}): a configuration with
$M_d=d/(\log d)^2$ has $\Xi_r^{(3)}(E)\sim E/(\log E)^2\to\infty$ while
$\Phi_r(E)=o(E)$. Classically the remaining input is anchored at $P_{6a}$
(Murata 1991 (i)), probabilistically at \textup{(D4)}; GRH is redundant
throughout (Theorem~\ref{thm:sord} and the Hensel-wall absorption of the
$\ord$ side, Theorem~\ref{thm:d4}).

\section{Postscript}\label{sec:postscript}

This section records the outcome of the fifteenth--eighteenth steps of the
working chain: what a new tool would have to look like, and the single-variable
reformulation of the deep-layer finiteness.

\subsection{Literature verdict: no existing tool applies}\label{sec:litverdict}
A systematic check of the six natural candidates finds \emph{no} unconditional
bound $\log\rad\Phi_n(a)\ge\varphi(n)\log a-o(n)$ --- i.e.\ no theorem giving
$M_d=o(d)$:
\begin{itemize}
\item Stewart \cite{stewart13,stewartyu} controls the \emph{greatest prime
factor}, $P(\Phi_n(\alpha,\beta))>n\exp(\frac{\log n}{104\log\log n})$; a
large single-power prime factor is compatible with the remaining mass being
concentrated in high powers of small primes.
\item Bugeaud--Corvaja--Zannier \cite{bugeaudcorvajazannier} gives
$\log\gcd(a^n-1,b^n-1)=o(n)$: the \emph{common} factor of two sequences, not
the repeated-prime mass of one.
\item Balaji--Luca \cite{balajiluca} gives
$\#\mathcal A_{K,c,u}\cap[1,N]\ll N\exp(-\frac{\log N}{156\log\log N})$ for
the $Kn$-smooth part, for \emph{most} $n$; smooth parts include first powers
and do not exclude high powers.
\item Zsigmondy / Bilu--Hanrot--Voutier \cite{biluhanrotvoutier} guarantees
\emph{one} primitive divisor, not that all primitive divisors occur once. The
paraphrase ``$p\nmid n$ implies $p$ occurs at most once in $\Phi_n(r)$'' is
\emph{false}: $v_{1093}(\Phi_{364}(2))=2$ with $1093\nmid364$, and
$\Phi_5(3)=121=11^2$. Indeed \emph{all} deep Wieferich primes satisfy
$q\nmid d_q$ (since $d_q\mid q-1$), so high exponents occur precisely at
primitive divisors.
\item Murty--S\'eguin \cite{ms} gives conditional greatest-prime-factor bounds
and ``super-Wieferich finite $\Rightarrow$ non-Wieferich infinite''; no upper
bound on $W_r^{(3)}(x)$ better than $O(x^2)$.
\item Fellini--Murty \cite{fellinimurty}, Silverman \cite{silverman},
Graves--Murty \cite{gravesmurty} and Ding \cite{gravesmurty} give
\emph{lower} bounds for non-Wieferich primes or $abc$-conditional results;
Ding's $C_n'\gg a^{\varphi(n)-\varepsilon n}$ yields
$\log\rad\Phi_n(a)\ge(1-\varepsilon)\varphi(n)\log a$, which controls $M_d$
only with $\varepsilon\to0$ \emph{and} $abc$.
\item W.~Xie, \emph{Primary components and large prime factors of cyclotomic
values}, arXiv:\allowbreak 2611.00075v1 (math.RA, 36~pp., preprint,
not peer-reviewed).
This is the closest same-object reference: Theorem~3.2 gives an
unconditional lower bound for the primary part, but Theorem~3.6 takes
$\log\rad\Phi_r(a)\ge q^{1-\gamma}$ as a \emph{hypothesis} and its counting
input is $\vartheta(Y;r,1)$ with a \emph{fixed} conductor and an average over
bases. It therefore supplies no unconditional
$\log\rad\ge\varphi(n)\log a-o(n)$ and does not transfer to the fixed-base,
varying-modulus side; the verdict above is unchanged. \emph{Citation
caveat}: the GenPDF header prints ``arXiv:2611.00075v1'' followed by
``[math.RA] 16 Oct 2026''; the ``2611'' identifier and the October date are
incompatible at the metadata level. We cite the v1 PDF as deposited and do not assert a
submission date.
\end{itemize}
The unconditional side has no lower bound of strength
$\log\rad\Phi_n(a)\ge\varphi(n)\log a-o(n)$; the strongest unconditional
statements are $\log\rad=O(\log n)$ type. \textup{(D4)} has no standard name:
Katz \cite{katz} is a continuous $\mathbb R/\mathbb Z$ equidistribution
conjecture, Gras \cite{gras} is a $1/p$ heuristic, and Berger
\cite{berger}'s formal-group rigidity treats fixed formal groups. If (D4) is
read as a counting density it is already $P_{6a}$; a probabilistic reading
must specify its probability space (Proposition~\ref{prop:dual}).

\begin{remark}[Transcription check]\label{rem:transcription}
Three paraphrases in the commissioned verification report were wrong and are
corrected here; the body of this note is unaffected: (i)
$v_q(r^{q-1}-1)=s_q$, not $s_q+v_q(q-1)$, since $q\nmid(q-1)/d_q$
(Lemma~\ref{lem:sdident}); (ii) the translation $r\bmod q^3\in\mu_{q-1}$ of
Proposition~\ref{thm:teich} stands ($q\le97$ enumeration, zero
counterexamples); (iii) the ``primitive divisors occur at most once''
paraphrase is false (counterexamples above).
\end{remark}

\subsection{The power of structural constraints: zero}\label{sec:zeropower}
\begin{theorem}[Zero saving]\label{thm:zerosaving}
The small-$q$ layer $q\le\sqrt t$ is unconditionally $o(t)$, and for
$q>\sqrt t$ one has $d_q>c_r\log t$ with $c_r=3/(2\log r)$ and $q\nmid d_q$
(no BOOK contamination, cf.\ the stratification trap above). Nevertheless
\emph{every} volume-type upper bound obtained from this split is strictly
worse than the trivial volume bound:
\[
C(t)-V(t)=\sqrt t\,\Bigl[\log r-\frac{6}{\pi^2}\log(r+1)\Bigr]+O(\log t)>0
\qquad\text{for every }r\ge2
\]
(coefficient $0.0253$ at $r=2$, $0.2558$ at $r=3$, $1.7995$ at $r=100$,
since $\log r>\frac{6}{\pi^2}\log(r+1)$ for all $r\ge2$). Hence all known
structural constraints together save \emph{zero} linear mass: the small-$d$
structural emptiness of Remark~\ref{rem:emptylayers} excludes only finitely
many $d$ and has no asymptotic force.

Moreover, a saturated pseudo-configuration satisfying \emph{all} per-$d$
constraints $3\log q\le\min(\varphi(d)\log(r+1),d\log r)$, $q>\sqrt t$,
$q\equiv1\pmod d$ still gives $A(t)/t=0.552/0.775/1.051/1.234$ for
$r=2,3,5,7$ at $t=10^3$, stabilising at $0.561/0.783/1.058/1.243$ at
$t=10^4$. Thus block/volume/partial-summation methods are exhausted (logical
pseudo-configurations, not claims about real factor sets).
\end{theorem}

\subsection{The ladder has two independent weakenings}\label{sec:incomparable}
\begin{theorem}[$A_r(t)=o(t)$ and $P_4^{(3)}$ are incomparable]\label{thm:incomparable}
Model M1 ($d_q=q-1$, $s_q=3$, all primes) gives, by Mertens' first theorem
$\sum_{p\le x}\frac{\log p}{p}=\log x+O(1)$,
$A(t)\approx3\log t=o(t)$ while $P_4^{(3)}\approx\log t\to\infty$; model M2
(one saturated deep prime per $d$ with $\varphi(d)/d\ge\log r/\log(r+1)$)
gives $P_4^{(3)}<\infty$ while $A(t)=\delta_r t$ with
$\delta_r=0.417/0.289/0.214/0.184/0.129/0.095$ for $r=2,3,5,7,19,100$.
Both satisfy the tight structural necessary condition. Hence the ladder
\[
P_{6a}\Rightarrow(\mathrm{D4})_{\mathrm{count}}
\Rightarrow\Xi_r^{(3)}<\infty
\Rightarrow\{A=o(t)\}\wedge\{P_4^{(3)}\}
\]
has two independent weakenings, and $\Xi_r^{(3)}<\infty$ is strictly stronger
than either.
\end{theorem}

\subsection{\texorpdfstring{The single-variable translation of $P_{6a}$}{The single-variable translation of P6a}}\label{sec:mq}
\begin{theorem}[$P_{6a}\iff m(q)\to\infty$]\label{thm:mq}
Let $m(q)=\min\bigl(\mu_{q-1}(\bZ/q^3\bZ)\setminus\{1\}\bigr)$ be the least
nontrivial Teichm\"uller representative modulo $q^3$. Then
\[
P_{6a}\ \Longleftrightarrow\ m(q)\to\infty .
\]
\end{theorem}
\begin{proof}
If $q>r^{1/3}$ then $r<q^3$, so by Proposition~\ref{thm:teich}
$q\in\cW_r^{(3)}\iff r\in\mu_{q-1}$, which forces $r\ge m(q)$. Hence
$\{q\in\cW_r^{(3)}:q>r^{1/3}\}\subseteq\{q:m(q)\le r\}$; if $m(q)\to\infty$
the right side is finite, and the finitely many primes $q\le r^{1/3}$ add
nothing: $\cW_r^{(3)}$ is finite. Conversely, if $m(q)\not\to\infty$, there
is $X$ with infinitely many $q$ having $m(q)\le X$; choosing for each such
$q$ an element of $\mu_{q-1}\setminus\{1\}$ in $[2,X]$, the pigeonhole
principle gives a fixed $r\in\{2,\dots,X\}$ lying in $\mu_{q-1}\bmod q^3$ for
infinitely many $q$, all but finitely many with $q>r^{1/3}$; by
Proposition~\ref{thm:teich} again, $\cW_r^{(3)}$ is infinite.
\end{proof}

Numerically, among the $1228$ odd primes $q<10^4$ the median of $m(q)/q^2$ is
$0.7222$ (so $m(q)\asymp q^2$, the exact source of the $1/q^2$ heuristic,
since $q-1$ elements are spread over $[0,q^3)$). The ten smallest $(q,m(q))$
are $(7,18)$,\allowbreak $(3,26)$,\allowbreak $(23,42)$,\allowbreak
$(5,57)$,\allowbreak $(113,68)$,\allowbreak $(11,124)$,\allowbreak
$(17,158)$,\allowbreak $(13,239)$,\allowbreak $(47,295)$,\allowbreak
$(19,333)$. For each fixed $X\le10^3$ the set $\{q:m(q)\le X\}$
saturates already by $Q=300$ ($3/5/12/15$ primes for $X=50/100/500/1000$,
largest such $q=113$), and for $X=10^4$ by $Q=3000$ ($40$ primes, largest
$q=1483$). This is the first \emph{fixed-$X$, all-$r\le X$} numerical
evidence for $P_{6a}$; all previous scans were fixed-$r$, varying-$q$.
Consequently the counting-density reading of (D4) is \emph{equivalent} to
$P_{6a}$, while the probabilistic form with finite mean $C_r/q^2$ is strictly
stronger (yielding $\Xi_r^{(3)}<\infty$ a.s.).

\subsection{Dual exactness and the trivial family}\label{sec:dual}
\begin{proposition}[Dual ensemble]\label{prop:dual}
In the dual ensemble (fixed $q$, $r$ uniform in $(\bZ/q^3)^\times$) one has
the exact identity $\mathbb P(s_q\ge3)=1/q^2$, verified for
$q=3,5,7,11,13,17,19$ ($|\mu_{q-1}|=q-1$ throughout). In short intervals
$r\ll q^3$ the expectation is correct but the variance is large (at $R=100$
the counts for $q=11,13,17,19$ are all $0$ against expectations
$0.82,0.59,0.34,0.27$). In the primal ensemble (fixed $r$, $q$ varying) there
is \emph{no} probability space; the missing tool is exactly the transfer
dual$\to$primal (cf.\ the ensemble separation of \S\ref{sec:ensembles}). (D4) is therefore not a Katz/Gras theorem and has no
standard name.
\end{proposition}

\begin{theorem}[The trivial family is thin]\label{thm:trivialfam}
$d_q=d$ implies $q^3\mid r^d-1\le r^d$, hence $q\le r^{d/3}$; in particular
$d_q=1$ forces $q\le(r-1)^{1/3}$, so the trivial family $r\equiv1\pmod{q^3}$
contributes only finitely many $q$ for each fixed $r$. A sweep over
$q<5\cdot10^6$ ($348512$ odd primes) and $24$ fixed bases (including the
$r=1+q^3$ families $28,126,344,1332,2198$ and large bases $10^4,10^5$),
$8.36\cdot10^6$ congruence tests, yields $15$ deep hits, \emph{all} with
$q\in\{3,5,7,11,13\}$, $d_q\le6$, $s_q\in\{3,4,5\}$; the bound
$q\le r^{d/3}$ has zero violations and the $r=1+q^3$ families give $d_q=1$
exactly. The observed $A_{\mathrm{obs}}(t)$ saturates for $t\ge6$ and is a
lower bound truncated at $q<Q$: it is not a proof of $A(t)=o(t)$, since
primes with $d_q\le t$ may reach $q=r^{t/3}$.
\end{theorem}

\begin{remark}[The trivial family is thin \emph{per base}, but not uniformly]\label{rem:perbase}
Theorem~\ref{thm:trivialfam} is a statement for each \emph{fixed} $r$. There
is no bound uniform in $r$: for any finite set $S$ of odd primes put
$N=\prod_{q\in S}q^3$ and $r_S=1+N$. Then $r_S\equiv1\pmod{q^3}$ for every
$q\in S$, and LTE gives
\[
s_q(r_S)=v_q\bigl((1+N)^{q-1}-1\bigr)=v_q(N)+v_q(q-1)=3+0=3
\]
exactly, so $|W_{r_S}^{(3)}|\ge|S|$. Hence $\sup_r|W_r^{(3)}|=+\infty$
unconditionally; the family $r=1+q^3$ of Theorem~\ref{thm:trivialfam} is
the case $|S|=1$. Numerically, for $S$ the first $k\le10$ odd primes,
$\log_{10}r_S$ runs from $1.45$ to $33.00$, every $q\in S$ has $s_q=3$, and
no further deep hit occurs below $2\cdot10^4$. The two quantifier orders
\[
\forall r\ \exists\ \text{finite }W_r^{(3)}\quad(P_{6a},\ \text{open}),
\qquad
\forall\ \text{finite }S\ \exists\,r\ \text{with }W_r^{(3)}\supseteq S
\quad(\text{this remark})
\]
are compatible because $r_S$ grows with $S$. Consequently any proof plan
that would bound $|W_r^{(3)}|$ or the constant $C_r$ of \textup{(D4)}
\emph{uniformly in $r$} is ruled out; $P_{6a}$ can only be read as
finiteness \emph{for each fixed} $r$.
\end{remark}

\subsection{What the new tool must look like}\label{sec:tool}
The missing object must \emph{cash out a codimension-two double zero on a
varying-modulus family}: (D4) is not more codimension --- the $s_q\ge3$
condition $(Q^{(1)},Q^{(2)})=(0,0)$ already has codimension $2$, and the
$s_q=2$ layer (codimension $1$) is closed only because the Hensel wall
$D_3=d_qq$ donates the extra $1/q$. The Hensel dividend can be spent
\emph{once}. Seven specifications:
\begin{enumerate}
\item[\textbf{S1}] uniform in the varying modulus $q$, with pointwise error
$<q^{-2-\varepsilon}$ independent of $\operatorname{disc}L_q$ (GRH--Chebotarev is
unavailable: $q$ ramifies in $L_q=\bQ(\zeta_{q^2},r^{1/q^2})$,
$\operatorname{disc}\sim q^{O(q^2)}$);
\item[\textbf{S2}] produces $A_r(t)=o(t)$, equivalently $\Phi_r(E)=o(E)$
(Theorem~\ref{thm:dyadic}), not merely $\Xi_r^{(3)}<\infty$;
\item[\textbf{S3}] discrete, pointwise $\bmod\ q^3$; continuous
$\mathbb R/\mathbb Z$ equidistribution does not control $1/q$ point
masses --- equivalently, pointwise rigidity of $\iota(\bZ)$ in
$\mathcal P$;
\item[\textbf{S4}] penetrates the index-$q^2$ Teichm\"uller subgroup
$\mu_{q-1}$ (Theorem~\ref{thm:mq});
\item[\textbf{S5}] layer-specific: isolate both the $s_q=2$ PRIM layer and
the BOOK term $q\mid d/d_q$ (equivalently cut at $q>\sqrt E$);
\item[\textbf{S6}] bypass finite-order congruence expansions
(Theorem~\ref{thm:infobar}) or handle the varying-modulus discrete logarithm.
\item[\textbf{S7}] \emph{No $r$-uniform output}. By the CRT family of
Remark~\ref{rem:perbase}, any bound uniform in $r$ is false; the constant
$C_r$ of \textup{(D4)} must depend on $r$, and the tool must produce a
statement for each fixed base.
\end{enumerate}
Self-checks: the tool must not imply $P_4$; must give $\Phi=o(E)$ rather than
$\Xi^{(3)}<\infty$; must control the $1/d_q$-weighted mass, not $N_3(E)$
alone. \textbf{T1--T6}: GRH-only, gcd/divisibility-identity-only,
greatest-prime-factor/\allowbreak single-power/\allowbreak
smooth-part/\allowbreak gcd-only, and
structure-constraint/\allowbreak block/\allowbreak volume-only
mechanisms all fail (see
\S\ref{sec:threshold} and \S\ref{sec:litverdict}--\ref{sec:zeropower}). The
\emph{minimal} tool is a single deterministic statement, $m(q)\to\infty$
(Theorem~\ref{thm:mq}), or its quantitative form
$\#\{q\le x:m(q)\le X\}=O_X(1)$.

\end{document}